\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[margin=25.4mm]{geometry}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\wt}{wt}

\newcommand{\D}{\mathsf D}
\newcommand{\vm}{\mathsf v}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F_2}
\newcommand{\ks}{k^\ast}
\newcommand{\one}{\mathbf 1}
\newcommand{\sd}{\mathbin{\triangle}}
\newcommand{\single}[1]{\mathcal S_{#1}}
\newcommand{\doubletype}{\mathcal T}
\newcommand{\cube}{\mathcal Q}
\newcommand{\parity}[1]{[#1]_2}

\title[Odd elasticities in rank five]{Odd elasticities of finite abelian $2$-groups of rank five with four summands of order two}
\author{Wenkai Yang}
\address{Center for Combinatorics\\
Nankai University\\
Tianjin 300071, P.R. China}
\email{9820250116@nankai.edu.cn}

\date{}

\begin{document}
\begin{abstract}
For a finite abelian group $G$, let $\ks(G)$ be the smallest positive integer $k$ for which $\rho_{2k+1}(G)=k\D(G)+\lfloor\D(G)/2\rfloor$, if such an integer exists.
In 2015 Geroldinger, Grynkiewicz and Yuan conjectured eventual equality for noncyclic groups with $\D(G)\ge4$.
In 2016 Fan and Zhong established it when $\D(G)=\D^\ast(G)$.
In 2026 Geroldinger and Ribas asked for the value or the order of growth of $\ks(C_2^r\oplus C_{2n})$ under this hypothesis.
We prove that $\ks(C_2^4\oplus C_{2n})=\lceil(n+1)/4\rceil$ for every power of two $n\ge2$.
For $n\ge8$ we describe minimal zero-sum sequences of maximum length by integer weights with one exceptional configuration supported on an affine cube in the binary component.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $G$ be a finite abelian group with $|G|\ge3$.
A sequence over $G$ is a finite unordered collection of elements of $G$, with repetitions allowed.
A nonempty zero-sum sequence is minimal if it has no proper nonempty zero-sum subsequence.
Let $\B(G)$ and $\A(G)$ denote the sets of zero-sum sequences and minimal zero-sum sequences over $G$.
For $S\in\B(G)$ let $\mathsf L(S)$ be the set of integers $j\ge0$ such that $S$ is a product of $j$ minimal zero-sum sequences.
The $j$-th elasticity of $G$ is
\[
 \rho_j(G)=\max\bigcup_{\substack{S\in\B(G)\\j\in\mathsf L(S)}}\mathsf L(S)
 \qquad (j\in\N).
\]
Thus $\rho_j(G)$ is the largest possible number of factors in a second factorization of a product of $j$ minimal zero-sum sequences.
These invariants also describe the corresponding maxima for Krull monoids with class group $G$ in which each class contains a prime divisor (see \cite{GG,GGY}).

Let $\D(G)=\max\{|U|:U\in\A(G)\}$ be the Davenport constant of $G$.
For every $k\in\N$ we have $\rho_{2k}(G)=k\D(G)$ and
\begin{equation}\label{eq:bounds}
 k\D(G)+1\le\rho_{2k+1}(G)\le k\D(G)+\lfloor\D(G)/2\rfloor .
\end{equation}
Gao and Geroldinger \cite{GG} proved equality on the left for cyclic groups.
If equality holds on the right for one $k$, then it holds for $k+1$.
Indeed, for $U\in\A(G)$ of length $\D(G)$, multiplication by $U(-U)$ increases the two lengths by $2$ and $\D(G)$.
We denote by $\ks(G)$ the smallest positive integer $k$ for which equality holds on the right in \eqref{eq:bounds}, whenever it exists.

For $G=C_{n_1}\oplus\cdots\oplus C_{n_l}$ with $1<n_1\mid\ldots\mid n_l$, let $\D^\ast(G)=1+\sum_{i=1}^l(n_i-1)$.
In 2015 Geroldinger, Grynkiewicz and Yuan \cite{GGY} conjectured the existence of $\ks(G)$ for every noncyclic group with $\D(G)\ge4$.
Fan and Zhong \cite[Theorem~1.1]{FZ} proved this in 2016 under the hypothesis $\D(G)=\D^\ast(G)$.
For $G=C_2^4\oplus C_{2n}$ with $n\ge93$ odd, Geroldinger and Ribas \cite[Theorem~7.1]{GR} proved that equality on the right in \eqref{eq:bounds} fails for every $k$.
In this family $\D(G)=2n+5>\D^\ast(G)$.

In Section~8, Question~1 of \cite{GR}, Geroldinger and Ribas asked for the exact value or the order of growth of $\ks(C_2^r\oplus C_{2n})$ as a function of $n$ when $\D(G)=2n+r$.
In particular, they asked whether $\ks(G)$ grows linearly with $n$.
They proved that $\ks(C_2^r\oplus C_4)=1$ for all $r\ge1$ and excluded $k=1$ for $r\ge3$ and $n\ge 2^{r+4}+2(r+1)^2$ under the above hypothesis \cite[Theorems~4.4 and~6.3]{GR}.
Geroldinger and Ribas also record the bound $\ks(G)\le 2n-2$ for $n\ge3$ and $\D(G)=2n+r$, attributing it to Shi, Fan and Li \cite[Section~8]{GR}.
We answer their question for $r=4$ when $n$ is a power of two, and Proposition~\ref{prop:upper} improves this upper bound to $n/4+1$ whenever $4\mid n$ and $5\nmid n$.

\begin{theorem}\label{thm:main}
Let $n=2^a$ with $a\in\N$ and let $G=C_2^4\oplus C_{2n}$.
Then
\[
 \ks(G)=\left\lceil\frac{n+1}{4}\right\rceil .
\]
Equivalently, for every $k\in\N$ we have
\[
 \rho_{2k+1}(G)=k(2n+4)+n+2
 \quad\Longleftrightarrow\quad
 k\ge\left\lceil\frac{n+1}{4}\right\rceil .
\]
\end{theorem}

The upper bound follows from an explicit product of $2\ks(G)+1$ minimal zero-sum sequences.
For the lower bound with $n\ge8$, equality at $k=n/4$ would yield $n/2+1$ sequences of length $2n+4$ whose elements can be paired with their negatives.
Theorem~\ref{thm:structure} describes each such sequence by integer weights or by eight exceptional positions with labels in an affine cube.
For rank five and $n\ge70$, Chen and Savchev \cite[Proposition~4.1 and Corollary~5.3]{CS} proved that, in a minimal zero-sum sequence of maximum length, the cyclic sums of subsequences with sum in the subgroup generated by a distinguished element admit integer representatives that are additive under decompositions and bounded above by the lengths of those subsequences.
They determined the Davenport constant in rank five and described the longest minimal zero-sum sequences for large odd $n$ \cite[Theorems~5.8 and~5.9]{CS}.
Theorem~\ref{thm:structure} concerns powers of two $n\ge8$ and assigns a single system of integer weights to the individual positions such that all nonempty label relations satisfy \eqref{eq:weight}, except for the affine cube in \eqref{eq:cube}, for which no such representation exists.
It is the use of weights at individual positions that permits the replacements in Lemma~\ref{lem:compress}.
We match all but one of the sequences in pairs so that the principal projections in each pair are opposite.
A polynomial over $\F$ then detects a nonempty union of pairs disjoint from the remaining sequence.
Two cyclic quotients control the number of exceptional configurations that can occur together when these pairs are removed.

\section{The upper bound and the small cases}\label{sec:upper}

Let $\N$ be the set of positive integers and $[a,b]=\{i\in\Z:a\le i\le b\}$.
For a sequence $S=g_1\cdot\ldots\cdot g_l$ over $G$ let $|S|=l$, $\sigma(S)=\sum_{i=1}^lg_i$ and $\vm_g(S)=|\{i:g_i=g\}|$.
We distinguish the positions in $S$ even when their elements coincide.
For $I\subseteq[1,l]$ let $S_I=\prod_{i\in I}g_i$.
We use $T\mid S$ for a subsequence, $ST^{-1}$ for its removal, $-S=\prod_{i=1}^l(-g_i)$ and $\Sigma_0(S)=\{\sigma(T):T\mid S\}$, including the empty sum.
A sequence is zero-sum free if it has no nonempty zero-sum subsequence.
We extend homomorphisms to sequences by applying them at every position.
For $b\in\N$ let $G[b]=\{x\in G:bx=0\}$.

\begin{lemma}\label{lem:contraction}
Let $G=\langle g\rangle\oplus\langle e_1\rangle\oplus\cdots\oplus\langle e_s\rangle\cong C_m\oplus C_2^s$, where $m\ge2$ is a power of two and $\ord(g)=m$.
Then $\D(G)=m+s$.
If $U\in\A(G)$ has length $m+s$, $j$ is a nonnegative integer and $T\mid U$ is a nonempty proper subsequence with $\sigma(T)\in 2^jG$, then $|T|\ge2^j$.
\end{lemma}
\begin{proof}
In $\F[G]$ let $Y=1-X^g$ and $Y_i=1-X^{e_i}$ for $i\in[1,s]$.
The group algebra is the truncated polynomial ring in these variables with relations $Y^m=Y_1^2=\cdots=Y_s^2=0$.
Indeed, the variables generate the algebra and the $m2^s$ remaining monomials span an algebra of dimension $|G|=m2^s$.
Thus the augmentation ideal $I=(Y,Y_1,\ldots,Y_s)$ satisfies $I^{m+s}=0$.
For a zero-sum free sequence $S$ the product $\prod_{x\mid S}(1-X^x)$, with one factor for each position, is nonzero since only the empty subsequence contributes to $X^0$.
This proves the upper bound for $\D(G)$, and $g^{m-1}e_1\cdot\ldots\cdot e_s$ is zero-sum free.
Adjoining the negative of its sum yields a minimal zero-sum sequence of length $m+s$.

Replace $T$ in $U$ by its sum and remove one further position from $UT^{-1}$.
The resulting sequence is zero-sum free since any zero-sum subsequence lifts to a proper nonempty zero-sum subsequence of $U$.
For $\sigma(T)=2^jx$ we have $1-X^{\sigma(T)}=(1-X^x)^{2^j}\in I^{2^j}$.
The nonzero product belongs to $I^{m+s-|T|-1+2^j}$, whence $|T|\ge2^j$.
\end{proof}

We shall use the following consequence of counting positions.
If $\D(G)>2$ is even, then equality on the right in \eqref{eq:bounds} is equivalent to the existence of $2k+1$ minimal zero-sum sequences of length $\D(G)$ whose product splits into pairs $x(-x)$.
Indeed, a factor $0$ must occur in both factorizations and accounts for only one factor on each side.
With $b$ such factors the longer length is at most $b+(2k+1-b)\D(G)/2$.
Thus equality requires $b=0$, the maximum length in each factor of the short factorization and length two in each factor of the long one.

\begin{proposition}\label{prop:upper}
For $n\in\N$ with $4\mid n$ and $5\nmid n$, let $G=C_{2n}\oplus C_2^4$.
Then $\ks(G)\le n/4+1$.
\end{proposition}
\begin{proof}
By the Davenport constant formula in \cite[Lemma~1]{Zhao} (see also \cite[Proposition~3.1(c)]{GR}), $\D(G)=2n+4$ since the largest power of two dividing $2n$ is at least eight and $\D^\ast(C_2^4)=5$.
Let $m=2n$, $k=m/8+1$ and let $g,e_1,\ldots,e_4$ be a basis of $G$ with $\ord(g)=m$ and $\ord(e_i)=2$ for $i\in[1,4]$.
Then $k$ is an integer and $\ord(5g)=m$ since $5\nmid n$.
There exist $b_0,\ldots,b_k\in\langle e_1,e_2\rangle\setminus\{0\}$ with $b_0=e_1$, $b_k=e_2$ and $b_i\ne b_{i+1}$, since the set has three elements and $k\ge2$.
Let $a_0=0$, $t_0=2$, $t_i=0$ for $i\in[1,k-2]$ and $a_{i+1}=a_i+8-t_i$ for $i\in[0,k-2]$.
Then $a_{k-1}=m-2$.
Let $a_k=m$.

For $i\in[0,k-2]$ let $S_i$ have length five with $(-a_ig+b_i)(a_{i+1}g+b_{i+1})\mid S_i$ and, for $i=0$, also $e_3e_4\mid S_0$.
The binary components of these $2+t_i$ elements are independent.
Extend them to a basis of $C_2^4$ and adjoin the sum of the basis elements.
The remaining $3-t_i$ positions have cyclic component $-g$.
Then $\sigma(S_i)=(8-t_i-3+t_i)g=5g$.
Let $T_i$ have the same five binary components and cyclic component $-g$ throughout.
Thus $\sigma(T_i)=-5g$.
Since $\ord(5g)=m$ and the only nonempty zero-sum subsequence of the five binary components is the full sequence, both $(5g)^{m-1}S_i$ and $(-5g)^{m-1}T_i$ are minimal zero-sum sequences.

For the last two sequences let $h_1=b_{k-1}+b_k$, $h_2=e_3$, $h_3=e_4$ and $h=h_1+h_2+h_3$.
Let
\[
 \begin{aligned}
 S_{k-1}&=(-a_{k-1}g+b_{k-1})h_1h_2h_3(-g+b_{k-1}+h),\\
 T_{k-1}&=(a_kg+b_k)h_1h_2h_3(-g+b_k+h).
 \end{aligned}
\]
Their sums are $g$ and $-g$.
Both $b_{k-1},h_1,h_2,h_3$ and $b_k,h_1,h_2,h_3$ are bases.
Hence $g^{m-1}S_{k-1}$ and $(-g)^{m-1}T_{k-1}$ are minimal zero-sum sequences.

In the product of these $2k$ sequences, pair the powers of opposite generators, the two elements with binary component $b_i$ at the consecutive ends of the construction for $1\le i<k$, and the opposite elements $h_j,h_j$ for each $j$ in the last two sequences.
The remaining sequence consists of $e_1e_2e_3e_4$ and $\sum_{i=0}^{k-2}(8-t_i)+2=m$ elements with cyclic component $-g$.
Its negative $U_0$ has sum zero.
A nonempty zero-sum subsequence of $U_0$ must contain all $m$ elements with cyclic component $g$, since $e_1,\ldots,e_4$ are independent.
Its complement then has sum zero and is empty by the same independence.
Thus $U_0\in\A(G)$ and adjoining it completes the pairing.
\end{proof}

\begin{proposition}\label{prop:small}
We have $\ks(C_4\oplus C_2^4)=1$ and $\ks(C_8\oplus C_2^4)=2$.
\end{proposition}
\begin{proof}
Let $h=e_1+e_2+e_3+e_4$ when $\ord(g)=4$.
The three sequences
\[
 A=g^3(g+h),\qquad B=e_1e_2e_3e_4,\qquad T=\prod_{i=1}^4(g+e_i)
\]
have sum $h$.
Any two of their sets of subsequence sums intersect in $\{0,h\}$, and these sums occur only for the empty and the full subsequences.
Indeed, only the empty and full subsequences of $A$ and $T$ have cyclic component zero, and only the empty and full subsequences of $T$ have binary component in $\{0,h\}$.
Thus $A(-B),B(-T),T(-A)$ are minimal zero-sum sequences of length eight and their product splits into pairs.

Suppose now that $\ord(g)=8$ and $\rho_3(G)=18$.
In a pairing of three sequences of length twelve there is no pair within one sequence, so exactly six pairs join each two sequences.
Orienting the three sets of pairs cyclically, we obtain sequences $A,B,T$ of length six with common sum $s$ such that $A(-B),B(-T),T(-A)$ are minimal zero-sum sequences.
For any two of $A,B,T$ the sets of subsequence sums intersect precisely in $\{0,s\}$, and the only representations of $0,s$ are the empty and full subsequences.

Let $h=4g$ and let $\varphi:G\to G/\langle h\rangle\cong C_4\oplus C_2^4$ be the natural homomorphism.
For a sequence $S$ let $p_S(y)$ be the parity of the number of subsequences of $\varphi(S)$ with sum $y$.
Assign weights one and two to the low and high bits of the $C_4$ coordinate of $y$, and weight one to each binary coordinate of $y$ and each position variable.
The multilinear polynomial for $p_S$ over $\F$ has weighted degree at most $7-|S|$.
Indeed, the low bit of a subsequence sum is linear in the position variables, and the high bit is the sum of the high bits and the pairwise products of the low bits, of degree at most two.
The indicator of equality to $y$ is the product over the six bits of one plus the difference of the two bits.
It has weighted degree at most seven.
Summing over the position variables removes every monomial missing one of them, so the surviving monomials have weight at most $7-|S|$ in the bits of $y$.

If none of $A,B,T$ has a proper nonempty subsequence with sum $h$, remove one position from each to obtain $A',B',T'$.
A common projected sum has three representatives in a coset of order two, so two coincide.
They can only equal zero, since no proper subsequence has sum $s$.
Over zero each sequence has just the empty subsequence.
Hence $p_{A'}p_{B'}p_{T'}$ is the indicator of zero, of weighted degree seven, whereas the product has weighted degree at most six.

We may therefore assume that a proper nonempty subsequence of $A$ has sum $h$.
Then $s\ne h$ and neither $B$ nor $T$ has a subsequence with sum $h$.
Let $B'$ be obtained from $B$ by removing one position.
For position variables $x$ of $A$ and the corresponding subsequence $A_x$, the polynomial
\[
 p_{B'}(\varphi(\sigma(A_x)))p_T(\varphi(\sigma(A_x)))
\]
has degree at most $(7-5)+(7-6)=3$, since each substituted bit has degree at most its weight.
It is the indicator of $\sigma(A_x)\in\{0,h\}$.
Indeed, in a common nonzero coset two representatives would have to equal $s$, necessarily from $A$ and $T$.
But $B'$ cannot represent $s$ or $s+h$, since the latter is represented by the complement in $A$ of a subsequence with sum $h$.
Over zero both factors equal one.

By Lemma~\ref{lem:contraction} a subsequence with sum $h$ has length at least four.
Restrict the last polynomial to any four positions of $A$, setting the other variables equal to zero.
The sum of its values is zero in $\F$ since its degree is less than four.
The empty subsequence contributes one, so the four positions have sum $h$.
Comparing four-subsets differing in one position yields $A=x^6$ with $4x=h$ and $\ord(x)=8$.
In $G/\langle x\rangle\cong C_2^4$ each of $B,T$ has a proper nonempty subsequence with sum zero since $\D(C_2^4)=5$.
The two original sums must both equal $7x$, as $\Sigma_0(A)=\{0,x,\ldots,6x\}$.
This contradicts $\Sigma_0(B)\cap\Sigma_0(T)=\{0,s\}$.
Proposition~\ref{prop:upper} completes the proof.
\end{proof}

For $n\ge8$ a power of two, Proposition~\ref{prop:upper} and the persistence of equality in \eqref{eq:bounds} reduce Theorem~\ref{thm:main} to
\begin{equation}\label{eq:exclusion}
 \rho_{n/2+1}(G)<\frac n4\D(G)+\frac{\D(G)}2
 \qquad\text{for }G=C_{2n}\oplus C_2^4.
\end{equation}
Equivalently, we must exclude a product of $n/2+1$ minimal zero-sum sequences of length $2n+4$ which splits into pairs $x(-x)$.
In each sequence we shall remove the elements of order two and pass to the quotient by their span.
Removing $4-s$ such positions yields a minimal zero-sum sequence of length $2n+s$ over $C_{2n}\oplus C_2^s$, as we show in Section~\ref{sec:blocks}.
This accounts for the range $0\le s\le4$ in Theorem~\ref{thm:structure}.

\section{Integer weights for minimal zero-sum sequences of maximum length}\label{sec:local}

Throughout Sections~\ref{sec:local}--\ref{sec:signs} let $m=2n$, where $n\ge8$ is a power of two, and let
\[
 G=\langle g\rangle\oplus H_0\cong C_m\oplus C_2^s,\qquad 0\le s\le4,\qquad \ord(g)=m.
\]
We allow the decomposition to vary.
Let $\pi:G\to G/G[2]\cong C_n$ be the natural homomorphism.
When $g$ is specified we identify $\pi(g)$ with $1$.
A position of $\theta g+h$, with $h\in H_0$, has label $h$ and column $(\parity{\theta},h)$ in $G/2G$, where $\parity b$ denotes the residue of $b$ in $\{0,1\}$ modulo two.
An odd or even position is one with $\theta$ odd or even.
We use binary linear algebra on elementary abelian $2$-groups and identify a set of positions with its incidence vector.
A column relation is a set whose columns sum to zero.
The space of column relations is denoted by $W$.

\begin{theorem}\label{thm:structure}
Let $U\in\A(G)$ have length $m+s$.
Exactly one of the following assertions holds, with a suitable decomposition as above in each case.
\begin{enumerate}
\item There are integers $\lambda_i$ and $h_i\in H_0$ such that $U=\prod_{i=1}^{m+s}(\lambda_i g+h_i)$, $\sum_i\lambda_i=m$ and
\begin{equation}\label{eq:weight}
 1\le\lambda(I):=\sum_{i\in I}\lambda_i\le |I|
 \qquad\text{whenever }\varnothing\ne I\subseteq[1,m+s],\quad \sum_{i\in I}h_i=0.
\end{equation}
The weights at positions projecting to $0$ and $1$ under $\pi$ are $0$ and $1$, in that order.
\item We have $s=4$ and
\begin{equation}\label{eq:cube}
 U=g^{m-4}\prod_{i=1}^4\big((n/2+1)g+v+a_i\big)
            \prod_{i=1}^4\big((n/2)g+v+a_i+c\big),
\end{equation}
where $a_1,\ldots,a_4$ form an affine basis of a subgroup $D\cong C_2^3$ of $H_0$, $v\in H_0\setminus D$ and $c=a_1+\cdots+a_4$.
\end{enumerate}
In both cases $\vm_1(\pi(U))\ge m-s$.
In the first case $g$ may be any element of $U$ projecting to the specified generator of $C_n$.
\end{theorem}

We call the positions projecting to this generator principal positions.
In \eqref{eq:cube} the eight labels in $v+D$ form the affine cube.
The four labels $v+a_i+c$ are precisely the other four points of this cube, since in an affine basis no two points have difference $c$.
The sequence in \eqref{eq:cube} is minimal zero-sum.
Indeed the four labels $v+a_i+c$ form a linear basis and each $v+a_i$ is the sum of the other three basis elements.
For $j$ of the four odd positions in the cube the number of even positions needed to cancel their labels is $j$ if $j$ is even and $4-j$ if $j$ is odd.
The resulting cyclic component is $jg$ modulo $m$.
Together with at most $m-4$ positions of $g$ this yields zero only for the empty and full subsequences.

\begin{lemma}\label{lem:gram}
Let $U$ be as in Theorem~\ref{thm:structure}.
Its even positions have independent labels, say $e_1,\ldots,e_t$.
We have $0\le t\le s$ and $s-t$ even.
The columns span $G/2G$.
If $\bar h_i$ are the labels of the odd positions modulo $\langle e_1,\ldots,e_t\rangle$, then
\begin{equation}\label{eq:gram}
 \sum_i\bar h_i=0,\qquad \det\left(\sum_i\bar h_i\bar h_i^{\mathsf T}\right)=1
 \quad\text{over }\F .
\end{equation}
\end{lemma}
\begin{proof}
There is an odd position, since the even positions belong to a subgroup isomorphic to $C_{m/2}\oplus C_2^s$ with Davenport constant $m/2+s<m+s$ by Lemma~\ref{lem:contraction}.
Remove an odd position and let $f_1,\ldots,f_s$ be any basis of $H_0$.
By the group algebra argument in Lemma~\ref{lem:contraction}, the nonzero product for the remaining $m+s-1$ positions equals the product of the linear parts, since all higher degrees vanish.
For $\theta g+\sum_j b_jf_j$ the linear part is $\parity{\theta}Y+\sum_j b_jY_j$, where $Y=1-X^g$ and $Y_j=1-X^{f_j}$.
Each linear form in $Y_1,\ldots,Y_s$ has square zero, so a dependent family of such forms has zero product by expressing one as a sum of the others.
Thus the even labels are independent.
The number of odd positions is even, whence $t\equiv s\bmod 2$.

We may now assume $f_i=e_i$ for $1\le i\le t$.
If $h$ is the label of the removed odd position, replace $g$ by $g+h$.
This translates all odd labels by the same vector and makes the removed label zero.
The sum of the projected labels is zero, and the matrix in \eqref{eq:gram} is unchanged under the translation since their number is even and their sum is zero.
In the new basis the even positions contribute $Y_1\cdots Y_t$, so only $Y$ and the last $s-t$ binary variables can contribute from the odd factors.
The multiplier of $Y^{m-1}Y_1\cdots Y_s$ is the sum of the maximal minors of the matrix with columns $\bar h_i$, by expanding the product of the linear forms.
The removed zero column makes no contribution.
Over $\F$ each minor equals its square, so the Cauchy--Binet identity yields \eqref{eq:gram}.
This also proves the spanning assertion, using the odd position with label zero.
\end{proof}

By Lemma~\ref{lem:gram}, the even labels either form a basis or span a subgroup of codimension two or four.
We first reduce the rank in two cases in which the weights can be recovered from a shorter sequence.
For the rest of this section and Section~\ref{sec:signs}, let $U\in\A(G)$ have length $m+s$.
We call $U$ reduced if $\pi(x)\ne0$ for every $x\mid U$ and no linear form on $G/2G$ has value one at precisely two positions of $U$.
The last condition means that the coordinate functions on $W$ are distinct, since the space of evaluations of the linear forms is $W^\perp$.
All these functions are nonzero since $\one\in W$.

\begin{lemma}\label{lem:restore}
It suffices to establish the alternatives in Theorem~\ref{thm:structure} for reduced sequences over $C_m\oplus C_2^s$ with $1\le s\le4$.
\end{lemma}
\begin{proof}
We first describe two operations, each decreasing $s$ by one.
If $\pi(z)=0$ for $z\mid U$, then $\ord(z)=2$ and $z\notin 2G$ by Lemma~\ref{lem:contraction}.
Remove $z$ and pass to $G/\langle z\rangle$.
A proper nonempty zero-sum subsequence in the quotient would lift to a subsequence with sum $0$ or $z$, contrary to minimality, in the second case after adjoining $z$.
If a linear form on $G/2G$ has value one precisely on $x,y$, replace $xy$ by $x+y$ and pass to the kernel of the induced form on $G$.
Any proper nonempty zero-sum subsequence lifts by expanding $x+y$ if necessary.
By Lemma~\ref{lem:gram} there are at least $m$ odd positions, so the form is nonzero on $H_0$.
Its kernel contains $g+h$ for some $h\in H_0$ and is isomorphic to $C_m\oplus C_2^{s-1}$.
The quotient in the first operation has the same type since $z\notin2G$.
In both cases the length is $m+s-1$ and the induced map on the cyclic quotients by the subgroups of elements of order dividing two is an isomorphism.
We use these isomorphisms to identify the cyclic quotients at all stages.

Repeat either operation whenever possible.
For $s=0$ a minimal zero-sum sequence of length $m$ consists of $m$ equal generators.
Indeed, the partial sums up to but excluding the full sum, including zero, exhaust $C_m$ in any order, so interchanging adjacent positions preserves the one partial sum that can change.
If the terminal sequence has the form \eqref{eq:cube}, then no operation has occurred, since both the initial and terminal values of $s$ must be four.

Suppose the terminal sequence has weights as in \eqref{eq:weight} over $C_m\oplus C_2^{s'}$.
For a label relation $I$, including the empty one, its complement is also a label relation.
Consequently $0\le\sum_{i\in I}(1-\lambda_i)\le s'$.
The coordinate functions on the space of label relations are nonzero and distinct, since this space contains $W$.
Thus they are pairwise independent for the uniform distribution.
Conditioning the last sum on the $i$-th coordinate being zero or one yields the two averages $(s'\mp(1-\lambda_i))/2$.
Hence $|1-\lambda_i|\le s'$.

Each terminal position represents a set of $b\le1+s-s'$ original positions, and each set removed in a quotient operation has prescribed total weight zero.
Prescribe weights on the original positions congruent to their projections modulo $n$, with the indicated totals and with weights zero and one on projections zero and one.
If a set contains a different projection, that position can absorb any required multiple of $n$.
Otherwise the prescribed total and the number of principal positions are congruent modulo $n$ and differ by at most $s'+b+1\le6<n$ for a terminal set, or by at most $b\le5$ for a removed set.
They are therefore equal.
The weight of each intermediate position is the sum of the prescribed weights on the original positions it represents.

In reversing a quotient operation, lift the cyclic generator and the binary basis and adjoin $z$ to the latter.
The lifted binary elements have order two since $\langle z\rangle\cap2G=\{0\}$.
A nonempty label relation projects, after omitting $z$ if present, to a nonempty label relation, since $z$ alone is independent.
Its weight is unchanged and its length does not increase under projection.
In reversing a contraction, extend the binary basis of the kernel by an element $e$ of order two on which the form is one.
Both restored positions have $e$-coordinate one, and their cyclic components differ from the prescribed weights by the same multiple of $n$ modulo $2n$, since the weights sum to the weight of $x+y$.
Replacing $e$ by $e+ng$ if necessary corrects both components.
Every label relation contains both positions or neither, and contraction preserves the weight and can only shorten the relation.
This proves \eqref{eq:weight} after all reversals.

The labels with $\lambda_i\le0$ are independent by the lower bound in \eqref{eq:weight}, and those with $\lambda_i>1$ are independent by the upper bound.
Thus at most $2s$ positions are not principal.
For a principal position $g+h$ we can replace $g$ by $g+h$.
The new labels are $h_i+\parity{\lambda_i}h$.
A new label relation of even weight is an old one.
For odd weight take the symmetric difference with the specified principal position to obtain an old relation.
If this adjoins the position, the resulting positive even weight is at least two.
If this removes it, the resulting weight is nonnegative, including when the relation is empty.
In either case \eqref{eq:weight} follows, with the upper bound obtained by the same change of length and weight.
\end{proof}

We now consider a reduced sequence $U$ with $s>t$, where $t$ is the number of even positions.
For the first alternative of Theorem~\ref{thm:structure} we shall determine the weights by pairing odd positions with equal labels.
Form as many disjoint pairs of this kind as possible.
Let $S$ be the set of labels of odd multiplicity among the odd positions, and let $T_0$ consist of the even positions and one remaining position for each label in $S$.

\begin{lemma}\label{lem:oddlabels}
If $s-t=2$, each of the four cosets of $\langle e_1,\ldots,e_t\rangle$ contains one or three elements of $S$.
If $s-t=4$, then $|S|\in\{6,10\}$.
In the latter case the six-element set among $S$ and $H_0\setminus S$ is an affine circuit, that is, its only nonempty even subset with sum zero is the whole set.
\end{lemma}
\begin{proof}
In dimension two the matrix in \eqref{eq:gram} has zero diagonal and off-diagonal entries one.
Thus the multiplicity at $(1,1)$ is odd, and the zero sum and even length force odd multiplicities in the other three cosets.
Each coset has at most four elements.

In dimension four we have $t=0$.
For $S$ and its complement the sum of the labels is zero and the matrix in \eqref{eq:gram} is the same, since $\sum_{x\in H_0}xx^{\mathsf T}=0$.
Both sets span $H_0$ affinely, since translating the labels preserves this nonsingular matrix.
Thus the matrix $V$ with columns $(1,h)$ for either set has rank five, and the sum of the columns is zero.
Each set therefore has at least six elements.

Suppose $|S|=8$.
Every proper nonempty column relation has length four, since neither a relation nor its complement can have length two.
All vectors in $\ker V$ have weight divisible by four, so the identity $|I\sd J|=|I|+|J|-2|I\cap J|$ shows that $\ker V$ is self-orthogonal.
Hence $\ker V\subseteq\operatorname{im}V^{\mathsf T}$.
But $VV^{\mathsf T}$ has rank four by \eqref{eq:gram}, so $\dim(\ker V\cap\operatorname{im}V^{\mathsf T})=5-4=1$, whereas $\dim\ker V=3$, a contradiction.
The six columns on the smaller side have only the full nonempty relation.
\end{proof}

The following comparison holds for every $U\in\A(G)$ of length $m+s$, including the case $s=t$ in Section~\ref{sec:signs}.
Suppose $U$ contains $q$ disjoint subsequences of length $b\in\{1,2\}$ with sums $bd_1g,\ldots,bd_qg$.
If the $d_i$ are not all congruent modulo $m/b$, then
\begin{equation}\label{eq:divisor}
 q\le r=\gcd(m/b,d_2-d_1,\ldots,d_q-d_1)\le m/(2b).
\end{equation}
Indeed, $r$ is a proper divisor of $m/b$.
If $q>r$, the union of any $r$ of the subsequences has length $br$ and sum in $brG$ since the $d_i$ are congruent modulo $r$.
The sum cannot lie in $2brG$ by Lemma~\ref{lem:contraction}, since $2br$ is a power of two and $br\le m/2$.
Thus the corresponding $r$ integers $d_i$ sum to $r$ modulo $2r$.
Interchanging one index shows that all $d_i$ are congruent modulo $2r$, contrary to the definition of $r$.

Returning to $s>t$, let $P$ be the number of pairs in the construction of $T_0$.
If $s-t=2$, let $k$ be the number of cosets with three labels in $S$.
Then $|S|=4+2k$ and $P=n-1-k$.
If $s-t=4$, Lemma~\ref{lem:oddlabels} yields $P=n-1$ or $n-3$.
In particular $P\ge n-5$.

\begin{lemma}\label{lem:unitpairs}
After a change of generator all $P$ pairs have sum $2g$.
Let $T$ consist of $T_0$ and $a$ of the pairs, where $0\le a\le P-(n-5)$.
For a nonempty column relation $I$ on $T$ let $\sigma(U_I)=2f(I)g$ with $1\le f(I)\le n-1$.
Then
\begin{equation}\label{eq:short}
 f(T)=n-P+a,\qquad 2f(I)\le |I|,\qquad f(I)+f(T\setminus I)=f(T)
\end{equation}
where $f(\varnothing)=0$ and we identify $T$ with its set of positions.
\end{lemma}
\begin{proof}
The sum of each pair is $2d_i g$ with $d_i$ odd by Lemma~\ref{lem:contraction}.
Since $P\ge n-5>n/4$, \eqref{eq:divisor} with $b=2$ shows that all $d_i$ are congruent modulo $n/2$.
If they are congruent modulo $n$, replacing $g$ by $d_1g$ suffices.

Suppose there are two distinct residues modulo $n$.
Since $P\ge n-5\ge n/2-1$, we can reserve $n/2-1$ pairs including both residues.
Let $d$ be the negative of the sum of their $d_i$.
Since $d$ is odd and $d\equiv d_i\pmod{n/2}$, replacing $g$ by $dg$ makes the new multipliers of $2g$ equal to $1$ or $1+n/2$, with total $-1$ modulo $n$ on the reserved pairs.
For $1\le j\le n/2-2$, set aside two of the reserved indices with different values and form a set of $j-1$ of the others.
Adjoining one or the other index yields both sums $j$ and $j+n/2$ modulo $n$.
Including the empty and full sums, only $n/2-1$ and $n/2$ are missing.

The other $n+s+2$ columns sum to zero and split into at least three minimal zero-sum sequences over $G/2G$, since $n+s+2>2(s+2)$ and $\D(C_2^{s+1})=s+2$.
Each part of this partition lifts to the corresponding positions of $U$, with length at most $s+2$.
The sum of each part is $2fg$ with $f\in\{n/2,n/2+1\}$, since otherwise some reserved pairs cancel the sum.
Lemma~\ref{lem:contraction} excludes $f=n/2$ since $s+2<n$.
Two parts with $f=n/2+1$ and reserved pairs with multipliers summing to $n-2$ now form a proper nonempty zero-sum subsequence, a contradiction.

After the change of generator let $2g$ be the common pair sum.
Then $f(T)=n-P+a\le5$ by taking the complement, and $|T|=2f(T)+s$.
For a proper nonempty relation $I$ in $T$, $f(I)\ge5$ would allow $n-f(I)$ of the $P-a\ge n-5$ pairs disjoint from $T$ to cancel its sum.
Thus $f(I)\le4$ for such $I$.
For $f(I)=1,2,4$ Lemma~\ref{lem:contraction} yields $2f(I)\le |I|$.
For $f(I)=3$ adjoin one pair and use the same lemma at $8g$.
The two complementary values of $f$ sum to at most $|T|/2=f(T)+s/2$ and their sum is congruent to $f(T)$ modulo $n$.
This proves \eqref{eq:short}.
\end{proof}

For a set of positions $B$ let $\theta(B)$ denote the sum of the cyclic components in $C_{2n}$ and let $\pi(B)=\pi(\sigma(U_B))$ denote its reduction modulo $n$.
Denote the individual cyclic coordinates by $\theta_i$ and the even positions by $E_i=c_i g+e_i$.
Whenever the columns of $T_0$ span $G/2G$, the following observation will be useful.
For each pair $xy$ let $B$ be a subset of $T_0$ whose column sum is the column of $x$.
The relations on $T_0$, together with $xy$ and $Bx$ for every pair, span all column relations.
Indeed, the last two relations can eliminate either or both positions of that pair.
Consequently any two positions of $T_0$ must be separated by one of these generating relations, since $U$ is reduced.

\begin{lemma}\label{lem:fibres}
If $s-t=2$, then $k=0$.
\end{lemma}
\begin{proof}
Suppose $k\ge1$, so $t=2$ and $s=4$.
Let $E_i=c_ig+e_i$ be the even positions.
If $k\ge2$, in each of two cosets with three labels there are two labels differing by $e_1$.
Each pair of these positions together with $E_1$ is a column relation of length three and thus has sum $2g$ by \eqref{eq:short}.
Their symmetric difference has length four and sum $(4-2c_1)g\in4G$.
By \eqref{eq:short} this sum is $4g$, so $c_1\equiv0\pmod n$, contrary to reduction.

Let $k=1$.
Denote the three positions in one coset by $X,X_1,X_2$ with labels $h,h+e_1,h+e_2$ and the other three odd positions of $T_0$ by $S_1,S_2,S_3$.
The columns span $G/2G$ since the four cosets are represented and $E_1,E_2$ are present.
Now $|T_0|=8$ and $f(T_0)=2$.
The relations on $T_0$ are generated by $T_0$ and $R_i=XX_iE_i$ for $i=1,2$, by their independence and the dimension three.
Each proper nonempty relation has sum $2g$.
Comparing $R_1,R_2,R_1\sd R_2$ yields $\pi(X)=1$ and $\pi(X_i)=1-c_i$.

For each pair $xy$ choose $B$ as above consisting of $X$ or some $S_j$ together with a subset of $\{E_1,E_2\}$.
In $T_0xy$ every proper nonempty relation has $f$-value one or two.
For a proper nonempty relation $R$ on $T_0$, comparison of $Bx,R,(B\sd R)x$ yields
\begin{equation}\label{eq:intersect}
 \pi(B\cap R)=1+f(Bx)-f((B\sd R)x)\in\{0,1,2\}.
\end{equation}
This holds for any representation $B$ of the column.
For the representations chosen above, if $X,E_i\in B$, taking $R=R_i$ contradicts \eqref{eq:intersect} since $1+c_i$ is odd and $c_i\not\equiv0\pmod n$.
If $B$ contains $S_j,E_i$, then $c_i\equiv2\pmod n$ by the same relation.
Both even positions cannot occur, by taking $R=R_1\sd R_2$.
For just one $E_i$ replace $B$ by $B\sd R_i$ and use $R_1\sd R_2$ in \eqref{eq:intersect}.
The intersection is $\{X_i\}$ with projection $-1$, a contradiction.
Thus all the chosen $B$ are single odd positions among $X,S_1,S_2,S_3$.
No generating relation separates $E_i$ from $X_i$, which contradicts reduction.
\end{proof}

\begin{lemma}\label{lem:ten}
The case $s-t=4$ and $|S|=10$ is impossible.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:oddlabels} the six points complementary to $S$ form an affine circuit.
In the even weight subspace of $C_2^5$ the six vectors $0,\one+e_i$ for $1\le i\le5$ have the same property.
An affine map taking five of the first points to five of the second takes the last point to the last, by the sum relation.
Thus we may identify the ten labels with the vectors $e_i+e_j$ for $1\le i<j\le5$, or equivalently with the edges of the complete graph on five vertices.

For each quadrilateral $Q$ the four corresponding columns sum to zero.
By \eqref{eq:short}, $\theta(Q)=4-2\delta(Q)$ modulo $2n$, where $\delta(Q)\in\{0,1\}$, and $\theta(T_0)=6$ since $P=n-3$.
For an edge $e=ab$ of $Q=abcda$, let $z$ be the fifth vertex.
The three quadrilaterals $Q$, $R=abzca$ and $R'=abdza$ cover $e$ three times and every other edge once.
Consequently $2\theta_e\equiv6-2\bigl(\delta(Q)+\delta(R)+\delta(R')\bigr)\pmod{2n}$.
Since $\theta_e$ is odd, $\theta_e\equiv1$ or $3\pmod n$, and in the latter case every quadrilateral through $e$ has cyclic sum four modulo $2n$.

If every edge has value one modulo $n$, then $10\equiv6\pmod n$, a contradiction.
For an edge of value three modulo $n$, let $j$ count such edges in a quadrilateral through it.
Then $4+2j\equiv4\pmod n$ and $1\le j\le4$, so $n=8$ and $j=4$.
Any two edges lie on a common quadrilateral, whence every edge has value three modulo eight.
Summing the three quadrilaterals on any four vertices counts each of the six edges twice, so $12\equiv2\cdot6\cdot3\pmod{16}$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:circuit}
If $U$ is reduced and $s>t$, then the first alternative of Theorem~\ref{thm:structure} holds.
\end{lemma}
\begin{proof}
For $s-t=2$, Lemma~\ref{lem:fibres} shows that each of the four cosets modulo the span of the even labels contains the label of exactly one odd position of $T_0$.
The four distinct columns modulo the span of the even columns have rank three.
For $s-t=4$, Lemmas~\ref{lem:oddlabels} and~\ref{lem:ten} show that the six labels of $T_0$ form an affine circuit.
In both cases $P=n-1$, $|T_0|=s+2$ and the columns of $T_0$ have rank $s+1$.
Thus $T_0$ has only the full nonempty relation.
For each pair $xy$ there is a partition of $T_0$ into two sides $B,T_0\setminus B$ representing its column.
In $T_0xy$ the relation $Bx$ and its complement both have sum $2g$, by \eqref{eq:short}.
Interchanging $x,y$ shows that $x=y$ and $\pi(x)=\pi(B)=1$.
For any sides $B,B'$ of the partitions for two different pairs $xy,x'y'$, \eqref{eq:short} in $T_0xyx'y'$ yields
\begin{equation}\label{eq:cuts}
 \pi(B\cap B')=2-f((B\sd B')xx')\in\{0,1\}.
\end{equation}
The partitions separate each two positions of $T_0$ by the observation following Lemma~\ref{lem:unitpairs}.

Suppose $s-t=2$.
One side of each partition is a single odd position $S_j$ with possibly some even positions, since the four odd positions represent distinct cosets.
If one such side is $S_jE_i$, then $\pi(S_j)=1-c_i$.
In any other partition a side based at $S_j$ must contain $E_i$, since otherwise its intersection with $S_jE_i$ has projection $1-c_i\notin\{0,1\}$ by reduction, contrary to \eqref{eq:cuts}.
A side based at a different odd position cannot contain $E_i$, since the intersection would have projection $c_i\notin\{0,1\}$.
Thus no partition separates $S_j$ and $E_i$, a contradiction.
If $t=2$, the remaining possibilities keep the two even positions together, a contradiction.
Thus $t\le1$ and each partition has a singleton side.

If all partitions have a singleton side, at most one position is never a singleton, and all singletons have projection one.
There is exactly one exception since $\pi(T_0)=2$ and $4\le |T_0|\le6$.
Assign it weight $3-|T_0|$ and all other positions weight one.
Otherwise $s=4$, $t=0$, and there is a partition into triples $B,B'$.
Within each triple at most one position can have projection different from one.
Indeed a partition separating two such positions cuts a singleton from that triple, necessarily one of them, contrary to \eqref{eq:cuts} since its projection is odd.
Each triple has projection one, so it has precisely one exception, with projection $-1$.
Assign both exceptions weight $-1$ and the other positions weight one.
Every side of every partition then has weight one, since its size is one, three or five, its weight is congruent to one modulo $n$ and lies between $-2$ and $5$.

Assign weight one to both positions of every pair in $UT_0^{-1}$.
Then $\theta_i\equiv\lambda_i\pmod n$ at every position and the total weight is $2(n-1)+2=m$.
For each position $i$ let $\varepsilon_i=(\theta_i-\lambda_i)/n\bmod2$.
The cyclic sums and weights agree modulo $2n$ on $T_0$, on each pair $xy$ and on each $Bx$.
Thus $\varepsilon$ annihilates the space of column relations, so it is the evaluation of a linear form $(b,h)\mapsto\alpha b+\psi(h)$ on the columns.
Replacing $g$ by $g+\alpha ng$ and each $h\in H_0$ by $h+\psi(h)ng$ absorbs these errors, since $\theta_i$ and $\lambda_i$ have the same parity.

We now use the element at one position of a pair in $UT_0^{-1}$ as the generator $g$.
This change translates all odd labels by the same vector and makes the label of that position zero.
All weights are at most one.
If a nonempty label relation had nonpositive weight, remove this position if present.
The remaining relation is nonempty, its weight is between $-3$ and zero and it uses at most three positive positions.
If the remaining weight is odd, adjoin the position of $g$ to make the weight even.
The weight is now zero or $-2$, so at most one further disjoint pair from $UT_0^{-1}$ is needed to obtain a nonempty zero-sum subsequence.
Before adjoining the additional pair, at most four of the $n-1\ge7$ pairs contain a position of the relation.
Thus we can obtain a proper nonempty zero-sum subsequence, a contradiction.
This proves \eqref{eq:weight}.
\end{proof}

\section{When the even labels form a basis}\label{sec:signs}

By Lemmas~\ref{lem:restore} and~\ref{lem:circuit}, it remains to treat reduced sequences with $1\le s=t\le4$.
We show that in this case $s=4$ and $U$ has the form \eqref{eq:cube}.
Let the even positions be $E_l=c_lg+e_l$ and the $2n$ odd positions $X_i=\theta_i g+h_i$.
Then $c_l\not\equiv0\pmod n$ and $\sum_i h_i=w=\sum_l e_l$.
Each coordinate row on the odd labels has odd weight between $3$ and $2n-3$.
Indeed a row of weight one, or the sum of a row of weight $2n-1$ and the parity row, would have weight two on all the positions.
No two rows are equal or complementary on the odd positions, by applying the same argument to their sum.
For $s=4$ the odd labels consequently have affine dimension at least three, since on an affine space of dimension two there are just three nonconstant affine functions up to addition of a constant.

For a set $I$ of odd positions let
\[
 T(I)=\sum_{i\in I}\theta_i+
 \sum_{l\in\supp(\sum_{i\in I}h_i)}c_l\pmod{2n}.
\]
This is the cyclic coordinate after adjoining the unique set of even positions cancelling the label sum.
If $0<|I|<2n$, then $T(I)\not\equiv0\pmod{2n}$.
By Lemma~\ref{lem:contraction}, $T(I)\ne0\bmod8$ whenever the resulting length is positive and less than eight.

Let $A=\{l:c_l\equiv2\bmod4\}$ and $B(x,y)=\sum_{l\in A}x_ly_l$ over $\F$.
Let $T(\{i\})\equiv\varepsilon_i+4v_i\bmod8$ with $\varepsilon_i\in\{1,-1\}$ and $v_i\in\F$, and let $F_{ij}=v_i+v_j+B(h_i,h_j)$ for $i\ne j$.
For $|I|$ even we have
\begin{equation}\label{eq:corrected}
 T(I)\equiv\sum_{i\in I}\varepsilon_i+4\sum_{\{i,j\}\subseteq I}F_{ij}\pmod8 .
\end{equation}
Indeed, in the integer expansion of the parity of bits, the linear part is their sum, the quadratic part is $-2$ times the sum of their pairwise products and all higher parts are divisible by four.
Multiplication by $c_l$ removes the higher parts modulo eight.
Each $v_i$ occurs $|I|-1$ times on the right.

\begin{lemma}\label{lem:signs}
All $2n$ signs $\varepsilon_i$ coincide.
\end{lemma}
\begin{proof}
Let $P,N$ be the positive and negative index sets.
They have even sizes by \eqref{eq:corrected} for all $2n$ indices modulo four.
Suppose both are nonempty.
For $i\in P$, $k\in N$ we have $F_{ik}=1$, since a pair needs at most four even positions.
For distinct $i,j\in P$ and distinct $k,l\in N$ we obtain
\begin{equation}\label{eq:mixed}
 B(h_i+h_k,h_j+h_l)=F_{ij}+F_{kl}
 =1+\one_{\{s=4,\ h_i+h_j+h_k+h_l=w\}} .
\end{equation}
The first equality uses $F_{il}=F_{jk}=1$.
For the second, the four mixed pairs contribute zero in $\F$, and the length after adjoining even positions is less than eight except in the indicated case.
In that case $B(x,w+x)=0$ for every $x$.
For each $i,k$, summing \eqref{eq:mixed} over $j\ne i$ in $P$ and $l\ne k$ in $N$ yields the following parity restriction.
The left side is $B(h_i+h_k,w+h_i+h_k)=0$ and the number of summands is odd.
Thus the number of exceptions is odd and $s=4$.

Consider the sets of values $h_i+h_j$ on positive pairs and $w+h_k+h_l$ on negative pairs.
Their equality indicators have sum zero on every two by two rectangle by \eqref{eq:mixed}, and the sets have a common value $a$.
If both sets contain another value, say $b$ and $c$, the rectangle with rows $a,b$ and columns $a,c$ forces $b=c$.
Both sets must then be the same two-element set.
Exactly two different pair sums require exactly two labels with a repetition, since three distinct labels yield three different sums.
Thus the two sets must be $\{0,w\}$ and each sign lies in a coset of $\langle w\rangle$.
This contradicts affine dimension at least three.

Interchanging the signs if necessary, we may suppose all negative pairs have the same sum $u$.
Either $|N|=2$ or all negative labels coincide, so $\sum_{i\in N}h_i=u$.
There are at least three positive labels.
Otherwise, when the negative labels coincide the affine dimension is at most two.
When $|N|=2$ every coordinate must be nonconstant on $P$ by the row weights.
Two positive labels would then differ by $w$, so $u\in\langle w\rangle$ and the affine dimension is at most two.

Let $z=w+u$.
For each $i\in P$ the number of $j\in P\setminus\{i\}$ with $h_i+h_j=z$ is odd, by the sum in \eqref{eq:mixed}.
Moreover $F_{ij}$ is a constant plus the indicator of $h_i+h_j=z$ on positive pairs.
By \eqref{eq:corrected} any positive four-subset with an odd number of such pairs must have label sum $w$.
Partition the positive labels into orbits under $h\mapsto h+z$.
For $z=0$ each label has even multiplicity.
For $z\ne0$ each orbit consists of two labels of odd multiplicity, and the number of orbits is odd since the positive labels sum to $z$.
Thus in both cases there are at least three orbits, each containing two positions with label sum $z$.
Among representatives of three orbits two have sum different from $u$, since the three pair sums are distinct.
These two positions and a pair of sum $z$ from the third orbit form a positive four-subset with exactly one pair of sum $z$ and total label sum different from $u+z=w$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:swap}
The values $F_{ij}$ are constant on distinct indices.
\end{lemma}
\begin{proof}
Replacing $g$ by $-g$ if necessary, assume all signs are positive.
This negates the $\varepsilon_i$ when the generator changes and preserves $v_i,A$ and $F_{ij}$, since $-4\equiv4\pmod8$.
For any four-subset $I$, \eqref{eq:corrected} implies
\begin{equation}\label{eq:four}
 \sum_{\{i,j\}\subseteq I}F_{ij}=0
\end{equation}
unless $s=4$ and the label sum is $w$.

For an exceptional $I$ there are three disjoint pairs across $I$ and its complement with independent label differences.
Indeed, consider a maximum family of disjoint pairs with independent differences and suppose its size is at most two.
Let $L$ be the span of the differences.
Each side has at least two unmatched indices, and maximality places all their labels in one coset of $L$.
Translate this coset to $L$.
By the affine dimension bound some matched pair $(x,y)$ has both labels off $L$, with $x\in I$.
Let $L_0$ be the span of the other differences.
For an unmatched $z\in I$ and distinct unmatched $u,v$ in the complement, replace $(x,y)$ by $(x,v)$.
The new span intersects $L$ in $L_0$, so maximality forces $h_z+h_u\in L_0$.
Now replace the original pair by $(x,u),(z,y)$.
Their differences are both off $L$ and have sum in $L\setminus L_0$, hence are independent modulo $L_0$, a contradiction.

Independently interchange the two indices in each of the three pairs.
Of the resulting eight four-subsets, only the original one has label sum $w$.
The left side of \eqref{eq:four} has degree at most two in the three interchange variables, so the sum of its eight values over $\F$ is zero.
This proves \eqref{eq:four} also in the exceptional case.

More generally, suppose that symmetric values $F_{ij}$ on distinct indices sum to zero over the pairs of every $p$-subset, where $p$ is even and $2\le p\le n$.
Comparing two such sets differing only in $i,j$ shows that $F_{ik}+F_{jk}$ sums to zero over any $p-1$ other indices $k$.
Interchanging one of these indices shows that the differences are constant in $k$, hence zero since $p-1$ is odd.
By symmetry all $F_{ij}$ coincide.
For $p=4$ this proves the lemma.
\end{proof}

\begin{lemma}\label{lem:orthogonal}
Suppose that the restrictions $p_i$ of the odd labels to a nonempty set of coordinates are pairwise orthogonal for distinct indices.
Then $s=4$, all four coordinates are used and the labels consist of $2n-4$ zeros and the four vectors $w+e_l$.
\end{lemma}
\begin{proof}
For $p_i\ne0$ the corresponding linear form, extended by zero on the other coordinates, has weight $\wt(p_i)+\parity{\wt(p_i)}$ on all positions.
Indeed only the $i$-th odd label can contribute.
Reduction implies $\wt(p_i)\ge3$.
There is a nonzero restriction since the sum of the restrictions is the all-one vector.
Three coordinates would force equal rows.
In four coordinates a vector of weight four is not orthogonal to a vector of weight three, and weight four alone would force equal rows.
Thus all nonzero vectors have weight three and each occurs at most once.
The four vectors $w+e_l$ are an orthonormal basis with sum $w$, so each occurs once.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:structure}]
It suffices to obtain \eqref{eq:cube} under the assumptions of this section.
By Lemma~\ref{lem:signs} we may assume all signs are positive, replacing $g$ by $-g$ if necessary.

Two odd labels $h_a,h_b$ coincide, since $2n\ge16$ and the sum of the sixteen distinct labels in dimension four is zero, whereas $\sum_i h_i=w\ne0$.
With $X_a$ as generator the new labels are $h'_i=h_i+h_a$ and the cyclic components modulo $2n$ are $\theta'_i=\theta_i/\theta_a$ and $c'_l=c_l/\theta_a$.
For the new corrected sums we have $T'(I)=T(I)/\theta_a$ for even $|I|$.
Since all $c_l$ are even and $T(\{i\})\equiv T(\{a\})\pmod4$, we also have
\[
 T'(\{i\})\equiv
 \biggl(T(\{i\})+\sum_{l\in\supp(h_a)}c_l\biggr)/\theta_a\equiv1\pmod4.
\]
By \eqref{eq:corrected} and Lemma~\ref{lem:swap}, the corrected sums of pairs are constant modulo eight, and this property is preserved by the change of generator.
We omit primes, so $h_a=h_b=0$ and $\theta_a=1$.

We shall obtain orthogonality on a nonempty set of coordinates by comparing the corrected sums modulo a common power of two.
Using integer representatives of the cyclic components, let $T_i=T(\{i\})$ and
\[
 p=\gcd(2n,2c_1,\ldots,2c_s,T_1-1,\ldots,T_{2n}-1).
\]
Then $4\le p\le n$ since $c_l\not\equiv0\pmod n$.
Let $b_i=(T_i-1)/p\bmod2$ and $I_0=\{l:2c_l/p\ \text{is odd}\}$.
For distinct $i,j$ set
\[
 B_{ij}=b_i+b_j+\sum_{l\in I_0}h_{i,l}h_{j,l}\quad\text{in }\F,
 \qquad h_i=\sum_{l=1}^s h_{i,l}e_l .
\]
For even $|I|$, expanding each parity as in \eqref{eq:corrected} yields
\[
 T(I)\equiv |I|+p\sum_{\{i,j\}\subseteq I} B_{ij}\pmod{2p},
\]
since $4c_l\equiv0\pmod{2p}$ and each $b_i$ in the sum is counted $|I|-1$ times.

The values $B_{ij}$ are constant.
For $p=4$ this follows from the corrected pair sums modulo eight.
For $p\ge8$ and $|I|=p$ the corrected subsequence has length at most $p+s<2p$.
By Lemma~\ref{lem:contraction}, $T(I)\not\equiv0\pmod{2p}$, so the sum of the $B_{ij}$ over the pairs of $I$ vanishes.
The comparison of $p$-subsets in Lemma~\ref{lem:swap} proves constancy.
Since $b_a=0$ and $h_a=h_b=0$, comparing $B_{ai}$ and $B_{bi}$ for $i\notin\{a,b\}$ yields $b_b=0$.
Thus the common value $B_{ab}$ is zero, and $B_{ai}=0$ implies $b_i=0$ for all $i$.
If $I_0$ were empty, $2p$ would divide all the arguments of the greatest common divisor, since $p\mid n$.
Thus $I_0\ne\varnothing$.
The restrictions to $I_0$ are pairwise orthogonal, so by Lemma~\ref{lem:orthogonal}, $s=4$ and the odd labels consist of $2n-4$ zeros and the four vectors $w+e_l$.

All $2n-4$ positions with label zero equal $g$, by \eqref{eq:divisor} with $b=1$ since $2n-4>n$ and $\theta_a=1$.
For one or two of the other odd positions, $T(I)\equiv |I|\pmod4$.
If the positive representative of $T(I)$ exceeded $|I|$, it would be at least $|I|+4$.
We could then adjoin at most $2n-5$ positions of $g$ to obtain a proper nonempty zero-sum subsequence.
Thus $T_i=1$ and $T(\{i,j\})=2$ modulo $2n$ for the four nonzero labels.
Subtracting the corrected pair sum from the two singleton sums yields
\[
 2\sum_{l\in\supp(h_i)\cap\supp(h_j)}c_l\equiv0\pmod{2n}.
\]
The intersections run through all pairs of coordinates, whence $c_l+c_{l'}\equiv0\pmod n$ for all distinct $l,l'$.
Thus all $c_l$ are equal modulo $n$, and their common nonzero residue is $n/2$.

Replace each $e_l$ by $e_l+(c_l-n/2)g$.
These four elements have order two and still project to a basis modulo $\langle g\rangle$.
The corrected singleton sums change by $-2\sum_{l\in\supp(h_i)}(c_l-n/2)\equiv0\pmod{2n}$.
Denote the new basis elements by $e_l$ and let $w=\sum_{l=1}^4 e_l$ in this basis.
Since each nonzero odd label has weight three, the sequence is
\[
 g^{2n-4}\prod_{l=1}^4\bigl((n/2+1)g+w+e_l\bigr)
            \prod_{l=1}^4\bigl((n/2)g+e_l\bigr).
\]
This is \eqref{eq:cube} with $D$ the even weight subspace, $v=w+e_4$, $a_l=e_l+e_4$ and $c=w$.
The $2n-4$ positions of $g$ are principal, so the multiplicity bound holds also in this case.
Together with Lemmas~\ref{lem:circuit} and~\ref{lem:restore} this establishes the two alternatives and the multiplicity bound.

We finally show that the alternatives in Theorem~\ref{thm:structure} are mutually exclusive.
Suppose a sequence of the form \eqref{eq:cube} also has a representation as in the first alternative.
Since $2(m-s)>m+s$, the principal projection is unique, and by the last assertion of Theorem~\ref{thm:structure} in the integer-weight case we may use the repeated element $g$ of \eqref{eq:cube} as the generator.
Denote the four odd and four even positions in the cube by $O_i,E_i$, in the order of \eqref{eq:cube}, and let $R_i=\{O_i\}\cup\{E_j:j\ne i\}$ for $i\in[1,4]$.
For distinct $i,j$ we have $\sigma(U_{R_i})=g$ and $\sigma(U_{R_i\sd R_j})=2g$ by \eqref{eq:cube}.
Both sets are nonempty label relations of size four in any decomposition with generator $g$.
Since $n\ge8$, \eqref{eq:weight} forces $\lambda(R_i)=1$ and $\lambda(R_i\sd R_j)=2$.
It follows that $2\lambda(R_i\cap R_j)=\lambda(R_i)+\lambda(R_j)-\lambda(R_i\sd R_j)=0$.
The intersections $R_i\cap R_j$ run through all pairs of even positions, so the weights of any two even positions sum to zero.
Hence all four even weights are zero, contrary to $\pi(E_i)=(n/2)\pi(g)\ne0$.

The cube still satisfies the corresponding inequalities for sums of subsequences in $\langle g\rangle$.
Indeed, if a nonempty label relation contains $a$ principal positions and $j$ odd cube positions, its sum is $(a+j)g$ by the calculation following \eqref{eq:cube}.
The integer $a+j$ is positive (a nonempty selection of even cube positions alone has nonzero label sum), is bounded by the length of the subsequence and is additive under disjoint unions of label relations.
The preceding contradiction shows that these integer representatives cannot arise from a single system of weights representing each individual element of the sequence.
\end{proof}

\section{From minimal zero-sum sequences to blocks}\label{sec:blocks}

Suppose, contrary to \eqref{eq:exclusion}, that $n\ge8$ is a power of two and that $n/2+1$ minimal zero-sum sequences of length $m+4$ over $G=C_m\oplus C_2^4$, where $m=2n$, admit a pairing of all their positions into opposite elements.
Let $H=G[2]$ and let $\pi:G\to G/H$ be the natural homomorphism.
Thus $H\cong C_2^5$ and $G/H\cong C_n$.

In each sequence remove all positions projecting to zero and pass to the quotient by their span.
There are at most four such positions by Lemma~\ref{lem:gram}, since they are even.
No nonempty subset of them has sum in $2G$, since $H\cap 2G=nG$ and Lemma~\ref{lem:contraction} would force at least $n$ positions.
Thus their projections modulo the cyclic summand are independent.
If there are $4-s$ such positions, the quotient is isomorphic to $C_m\oplus C_2^s$ and has the same cyclic quotient $C_n$.
By the quotient operation in Lemma~\ref{lem:restore}, the remaining sequence is minimal zero-sum of length $m+s$.

By Theorem~\ref{thm:structure} each of these sequences has at least $m-s$ positions with the same principal projection.
In Section~\ref{sec:choice} we shall match all but one of the sequences in pairs with opposite principal projections.
For two principal positions paired in the original product, let $g$ and $-g$ be their elements in $G$, which we call roots.
Adjoining $m$ positions of $-g$ to the first sequence and $m$ positions of $g$ to the second preserves the pairing by matching the new positions across the two sequences.
We describe how to partition the resulting sequences into blocks, starting with the integer weights.

\begin{lemma}\label{lem:compress}
Suppose $U$ has the integer weights in Theorem~\ref{thm:structure}, has no position projecting to zero, and has $g$ as a principal position.
Let the labels of the principal positions span a subgroup $H_2$ of dimension $d$.
If there are $l$ other positions, they can be partitioned into $j=l-s+d$ nonempty sets whose label sums belong to $H_2$.
Replace each set by its sum, with weight the sum of its weights.
All resulting positive weights are one.
The zero-weight labels are independent and can be removed on passing to the quotient by their span.
The remaining sequence satisfies the lower bound in \eqref{eq:weight}.
\end{lemma}
\begin{proof}
Let $I_-$ and $I_+$ consist of positions of weight less than one and greater than one.
There are no zero weights before the replacements.
The labels on $I_-$ are independent, and those on $I_+$ are independent modulo $H_2$.
Indeed, a nonempty dependence in the latter quotient can be completed with principal positions to violate the upper bound in \eqref{eq:weight}.
If $d>0$ then $|I_-|\le s-1$, since a basis of negative labels could represent a nonzero principal label, contrary to the lower bound in \eqref{eq:weight}.
All labels span the binary component by Lemma~\ref{lem:gram}.
Thus the space of relations on the $l$ positions modulo $H_2$ has dimension $j=l-s+d$, contains the all-one vector and satisfies $j\le |I_-|$.
For $l=0$ the partition is empty.
For $j=1,2$ use the full set, or a proper nonempty relation and its complement.

Suppose $j=3$ and $|I_-|=3$.
The positive labels on $I_+$ form a basis modulo $H_2$.
Express each of the three negative labels in this basis, obtaining three relations.
Each positive basis label occurs once or three times by the full relation.
Let $J$ be the set occurring three times.
The total weight on the $l$ positions is $l-s=3-d$.
The three pairwise symmetric differences of the relations have total weight $2(3-d-\lambda(J))$.
Complete their label sums to zero with a basis of principal labels.
The total number of positions used for these three completions is at most $2d$, since the three sums add to zero.
Each completed relation has weight at least one.
Hence $3\le6-2\lambda(J)$, whereas $\lambda(J)\ge2$ if $J\ne\varnothing$.
Thus $J=\varnothing$ and the three relations partition the $l$ positions.

In the remaining cases $d=0$, $|I_-|=s$ and $|I_+|=j\in\{3,4\}$.
Express the positive labels in the negative basis.
The resulting $j$ relations have total weight $j+2\lambda(J)$, where $J$ consists of the negative labels occurring three times.
Since every relation has weight at least one and every label in $J$ has negative weight, $J$ is empty.

After replacement there are $m+d$ positions of total weight $m$, with labels in $H_2$.
The lower bound in \eqref{eq:weight} holds by expanding whole sets.
The zero-weight labels are independent by this lower bound.
After removing them and factoring out their span, each nonempty label relation lifts by adjoining some of them, with unchanged weight.
Let $z$ be the number of zero weights.
The principal labels span $H_2$ modulo the span of the zero-weight labels, a space of dimension $d'=d-z$.
There are $m+d'$ positions of total weight $m$.

Suppose $b$ weights are negative with sum $-a$.
The total excess of the positive weights over one is $a+b-d'\ge0$.
In a basis of principal labels the label sum on any nonempty set $I$ of negative positions has support of size at least $1-\lambda(I)$, since adjoining the corresponding basis positions completes a label relation.
For $b=1$ this yields $a\le d'-1$.
For $b\ge2$ partition the negative positions into two nonempty sets and consider their two label sums and the sum on their union.
Each basis element belongs to zero or two of the three supports, so $3+2a\le2d'$.
Hence $2\le b\le a\le d'-2\le2$, forcing $a=b=2$ and $d'=4$.
Thus $a+b=d'$ in every case, including $b=0$, and all positive weights are one.
\end{proof}

We now specify the blocks used in the proof.
An ordinary block of length $l\ge2$ has sum zero in the quotient under consideration and cost $l-2$.
In each of the next three types $g$ projects to a generator of $C_n$.
The direction of the block is the pair $\{\pi(g),-\pi(g)\}$.
For comparison within one direction, after choosing a common lift $g_0$ of one generator, a unit position means an element $\pm g_0+h$ with $h\in H$.
The two signs distinguish the projections $\pi(g_0)$ and $-\pi(g_0)$, and $h$ is the label relative to $g_0$.
Changing the lift translates all these labels by the same element of $H$.

\smallskip
\noindent\textit{Type $\single{d}$, $2\le d\le4$.}
For independent binary labels $h_1,\ldots,h_d$, the positive positions have values $g+h_i$, each with odd multiplicity.
For $p$ positive positions there are $p-d+1$ negative roots $-g$ and one special position $-(d-1)g+h_1+\cdots+h_d$.
The length is $2p-d+2$ and the cost is $d$.

\smallskip
\noindent\textit{Type $\doubletype$.}
For a binary basis $a,b,c,d$ let
\begin{equation}\label{eq:seven}
 F=\{0,a,b,c,d,a+c,a+d\},\qquad u=a+b,\quad v=c+d,\quad \tau=u+v .
\end{equation}
The root label $r_0$ belongs to $\{0,a,b,c,d\}$.
The positive positions have values $g+h$ with $h\in F\setminus\{r_0\}$.
For $p$ such positions there are $p-2$ negative roots $-g+r_0$ and two special positions $-g+u,-g+v$.
Counting the negative roots together with the positive positions, the labels of odd multiplicity are precisely $a,b,c,d$.
We call these four labels the leaves and $0$ the centre of $F$.
The length is $2p$ and the cost is four.

\smallskip
\noindent\textit{Type $\cube$.}
With the notation of \eqref{eq:cube}, the twelve positions are
\begin{equation}\label{eq:XYZ}
 X_i=(n/2+1)g+v+a_i,\qquad
 Y_i=(n/2)g+v+a_i+c,\qquad P_i=-g
 \quad(1\le i\le4).
\end{equation}
The cost is four.
We use $Z_i=X_i+P_i$, so $Y_i=Z_i+c$.

\smallskip
In the last three types the indicated elements are called the formal values.
We shall also use them modulo a subgroup $K\subseteq H$, allowing the actual elements to differ from the formal values by elements of $K$.
The binary labels are then evaluated by a linear map into $H/K$, possibly with a kernel.
All formal identities can be lifted by choosing arbitrary representatives in $H$ for a basis of the formal label space.
The resulting errors of the individual positions in $K$ are independent of the later choices of subsequences.

\begin{lemma}\label{lem:normalize}
Let $F,u,v,\tau$ be as in \eqref{eq:seven}.
If $J\subseteq F$ has even size and sum $\tau$, then $|J|=4$.
For any $x\in F\setminus J$ we can translate all labels by $x$, including $u,v$, and use the four elements of $J+x$ as the basis of leaves in \eqref{eq:seven}, up to interchanging the two special labels.
A prescribed root in $J$ becomes a leaf, and a root in $F\setminus J$ can be made the centre.
\end{lemma}
\begin{proof}
Modulo $\langle\tau\rangle$ the seven labels are distinct and miss just $\bar u=\bar v$.
The image of $J$ is a nonempty even zero-sum subset of these seven points.
It cannot have size two or six, by taking the complement in the eight-point space in the latter case.
It is therefore an affine plane.
After translation by $\bar x$ this plane misses zero.
Its four vectors have just the full nonempty linear relation, and their lifts sum to $\tau\ne0$.
Thus the four lifts form a basis.
The nonzero difference $\bar u+\bar x$ of two points off the original plane belongs to its direction space.
It partitions the four points into two pairs whose lifted sums are $u+x$ and $v+x$, since the two sums differ by $\tau$.
The remaining two possible labels after translation project to the other two nonzero directions of the plane.
Each is a cross sum of two leaves, since the two complementary pairs lifting one direction have sums differing by $\tau$.
These two cross sums share a leaf since their directions differ.
Relabeling the leaves yields \eqref{eq:seven}.
If the root is not in $J$, use it as $x$.
Translation of labels is compensated by changing $g$ by $x$ for both signs.
\end{proof}

\begin{lemma}\label{lem:types}
In Lemma~\ref{lem:compress} let $z$ be the number of new zero weights.
After passing to the indicated quotient, adjoin $m$ positions $-g$ and pair each positive root with a negative root.
The other positions form one block of type $\single{d-z}$ or $\doubletype$, or there are no other positions.
For \eqref{eq:cube} adjoining $m$ positions $-g$ and pairing the roots leaves one block of type $\cube$.
\end{lemma}
\begin{proof}
Let $d'=d-z$.
The sequence before adjoining the negative roots has length $m+d'$ and total weight $m$.
If $b$ weights are negative then their absolute values sum to $d'-b$.
Thus $b=0$ forces $d'=0$ and all positions equal $g$.
For $b=1$ the negative weight is $-(d'-1)$ with $d'\ge2$.
In a basis of positive labels its label needs all $d'$ basis elements by the positive lower bound on every nonempty label relation.
A nonzero positive label different from all the basis labels could replace at least two basis elements and shorten this representation.
The sum of all labels now forces each basis label to occur an odd number of times.
If $p$ positive positions have nonzero label, the number of positions of $g$ is $m+d'-1-p\le m-1$.
After pairing them with negative roots there are $p-d'+1$ negative roots, as required for type $\single{d'}$.

For $b=2$ we have $d'=4$ and both weights are $-1$.
There are $m+2$ positive positions with at least four distinct nonzero labels, so at most $m-2$ of them equal $g$.
The root label $0$ and four independent positive labels form an affine basis.
Each negative label has a unique odd representation in this affine basis.
It needs at least three labels by the lower bound on label relations.
The symmetric difference of the two representations has size at least four, by using both negative positions.
Thus both representations have size three and share just one point.
Translate that point to zero, adjusting the generator as in Lemma~\ref{lem:normalize}.
Translation preserves label sums on sets of even size, in particular on the sets of weight zero considered below.
The two negative labels are now $u,v$ as in \eqref{eq:seven}.
An additional positive label cannot be $u$ or $v$.
It cannot be $\tau$ or $\tau$ plus one leaf, since two positive labels summing to $\tau$ would cancel both negative labels with total weight zero.
Only cross sums of leaves from the two pairs remain.
Two disjoint cross sums are likewise excluded, so there are at most two and they share a leaf.
This proves the containment in $F$ after relabeling.
After adjoining the $m$ negative roots and pairing opposite roots, the odd multiplicity set of nonspecial labels has even size and sum $\tau$.
Lemma~\ref{lem:normalize} yields type $\doubletype$.
The assertion for \eqref{eq:cube} follows by pairing $m-4$ roots.
\end{proof}

\section{Pairings and the choice of subsequences}\label{sec:choice}

We return to the $n/2+1$ sequences in the assumed counterexample to \eqref{eq:exclusion}.
For each sequence the principal projection is determined by Theorem~\ref{thm:structure} after removal of the positions projecting to zero.
It is unique since $2(m-s)>m+s$ for $0\le s\le4$ and $m\ge16$.

\begin{lemma}\label{lem:matching}
The sequences can be matched in pairs, with one exception, so that the two sequences in each pair have opposite principal positions paired with each other in the original pairing.
\end{lemma}
\begin{proof}
Join two sequences by an edge for every original pair of principal positions between them.
The multigraph is bipartite since edges join opposite principal projections and these have order $n>2$.
For each vertex $i$ let $p_i$ be the number of principal positions, $o_i$ the number of other odd positions and $d_i$ its degree.
Then $\sum_i(p_i-d_i)\le\sum_i o_i$.

We claim that $|m-p_i|+o_i\le8$.
For a sequence over $C_m\oplus C_2^s$ after removal let $l=m+s-p_i$.
For a cube $l=8$ and $o_i=4$.
If $l\le s$, then $s-l+o_i\le s$.
Suppose $l>s$ in the integer case.
For $d>0$ in Lemma~\ref{lem:compress}, $l\le(s-1)+(s-d)\le2s-2$, so $l-s+o_i\le2l-s\le8$.
For $d=0$ the $l-s$ sets in that lemma have weight one and length at least two, since no single nonprincipal position has weight one.
A set of length $b$ contains an odd number of odd positions, at most $2b-3$.
Thus $o_i\le2l-3(l-s)$ and $l-s+o_i\le2s$.

For any vertex cover $I$ the vertices not in $I$ are independent, so $\sum_{i\notin I}d_i\le\sum_{i\in I}d_i$.
Consequently
\[
 m(n/2+1-2|I|)\le\sum_i|m-d_i|
 \le\sum_i\bigl(|m-p_i|+o_i\bigr)\le8(n/2+1)<3m.
\]
Hence $|I|\ge n/4$.
For a maximum matching we construct a vertex cover of the same size.
From the unmatched vertices on the left follow alternating paths, first by unmatched edges to the right and then by matched edges to the left.
No unmatched right vertex is reached, since the matching could then be enlarged.
The unreached left vertices and the reached right vertices cover every edge and contain one end of each matched edge and no other vertices.
Thus a matching of size $n/4$ exists.
\end{proof}

Call the unmatched sequence the central sequence and the others the peripheral sequences.
Let $t$ be the number of positions projecting to zero in the central sequence and $H_1$ their span.
Remove those positions and all peripheral positions projecting to zero from the pairing.
The remaining central sequence, denoted by $V$, has length $N=m+4-t$ and is minimal zero-sum modulo $H_1$.

\begin{proposition}\label{prop:initial}
There is a partition of the peripheral positions, with additional opposite pairs allowed, into ordinary blocks and blocks of types $\single{d},\doubletype,\cube$ modulo a subgroup $H_1\subseteq K\subseteq H$.
All positions project to nonzero elements, the original unremoved pairs are retained and, with $B$ the total cost and $e=\dim K$,
\begin{equation}\label{eq:budget}
 B+2(e-t)\le N-4.
\end{equation}
For $K=0$ each formal binary label space is embedded injectively in $H$.
\end{proposition}
\begin{proof}
In each matched pair use the two opposite elements of Lemma~\ref{lem:matching} as roots.
This is possible in the respective quotients by Theorem~\ref{thm:structure}, including the cube where the principal elements are equal.
Adjoin $m$ opposite roots to each sequence, pairing these new positions across the two sequences.
For the $i$-th peripheral sequence let $t_i$ be the number of removed positions, so the quotient is $C_m\oplus C_2^{s_i}$ with $s_i=4-t_i$.
Include all removed positions in the generators of $K$.

In the integer case use the partition in Lemma~\ref{lem:compress}.
For each set of length $b$ in the partition let $y$ be the sum of its original elements in $G$.
If the new weight is nonzero, adjoin the opposite pair $y,-y$.
Then $-y$ and the original set form an ordinary block of cost $b-1$, and $y$ belongs to the sequence of sums.
If the weight is zero, then $\pi(y)=0$.
In this case include $y$ in the generators of $K$ and use the set itself as an ordinary block of cost $b-2$.
Then $b\ge2$ since every original position now projects to a nonzero element.
The other new weights are one or among $-1,-2,-3$ by Lemma~\ref{lem:types}, so every additional position has nonzero projection.
With $z_i$ zero weights, the cost from the sets of Lemma~\ref{lem:compress} is $l-j-z_i$.
The remaining cost is $d-z_i$ by Lemma~\ref{lem:types}, for a total of $s_i-2z_i$.
For the cube use $z_i=0$ and cost four.
The formal labels in each quotient can be lifted to $H$ by lifting a basis.
When $K=0$ these labels are still independent on every basis.

The $t$ removed central positions had peripheral partners by minimality, and the other removed peripheral positions came in opposite pairs.
Consequently
\[
 e-t\le\frac{\sum_i t_i-t}{2}+\sum_i z_i,\qquad
 B\le\sum_i(4-t_i-2z_i).
\]
There are $n/2$ peripheral sequences, so $B+2(e-t)\le m-t=N-4$.
\end{proof}

For the same $V,H_1$ let $H_1\subseteq K\subseteq H$.
A configuration consists of $K$, a finite list of peripheral blocks modulo $K$ as in Section~\ref{sec:blocks} and a pairing of all their positions and those of $V$ into opposite elements in $G$.
We call this the actual pairing of the configuration to distinguish it from auxiliary pairings used only in $G/K$.
There are no pairs inside $V$ by its minimality modulo $H_1$.
The peripheral blocks may vary, subject to \eqref{eq:budget} with $e=\dim K$, nonzero projections at all positions and the following conditions on the formal labels.
For each block $\doubletype$ the kernel of its formal binary label map to $H/K$ must have dimension at most $e$.
If $K=0$, all formal label maps must be injective and every cube label space must have trivial intersection with $2G$.
Proposition~\ref{prop:initial} provides such a configuration.
Indeed, a block $\doubletype$ requires $s_i=d=4$, so its label map is injective before passage to $H/K$.
Moreover, the cube labels in \eqref{eq:cube} lie in a direct summand complementary to $\langle g\rangle$.

Among these configurations consider one of minimum cost $B$ and, subject to this, with the smallest number $\ell$ of peripheral positions.
We shall remove a nonempty union of pairs disjoint from $V$.
The remaining positions of a block need not form a block modulo $K$.
We may therefore enlarge $K$ to a subgroup $K'$ of $H$ and partition the remaining positions anew.
For the new cost $B'$ and number $\ell'$ of peripheral positions our aim is
\begin{equation}\label{eq:reduction}
 B'+2(\dim K'-t)\le B+2(e-t),\qquad
 B'<B\ \text{ or }\ (B'=B\ \text{ and }\ \ell'<\ell).
\end{equation}
In particular, a strict decrease in $B$ allows us to adjoin further opposite pairs with nonzero projection.
Once the conditions on the label maps are verified, \eqref{eq:reduction} contradicts the choice of the configuration.

The role of \eqref{eq:budget} in finding the pairs is to keep the degree of a polynomial below the number $(\ell+N)/2$ of pairs.
All polynomials below are evaluated over $\F$ on zero-one variables, with each positive power of a variable reduced to its first power.

\begin{lemma}\label{lem:pick}
In every configuration there is a nonempty union of pairs disjoint from $V$ with the following properties.
Each ordinary block is taken in full or missed.
In every other block the chosen positions have sum zero in the cyclic summand and in the formal binary label space before passage to $H/K$.
In type $\single{d}$ the parities of the counts of each positive label and of the negative roots all equal the choice bit of the special position.
If this bit is $z$, the chosen positive count minus the chosen negative root count is $(d-1)z$ as an integer.
In type $\doubletype$ the numbers of positive and negative positions taken are equal, including the special positions among the negative ones.
In type $\cube$ the choice bits $x_i,y_i,p_i$ of $X_i,Y_i,P_i$ satisfy
\begin{equation}\label{eq:cubebits}
 p_i=x_i,\qquad y_i=x_i+\sum_{l=1}^4 x_l .
\end{equation}
\end{lemma}
\begin{proof}
For a block of length $l$ and cost $b$ we construct a polynomial of degree at most $(l+b)/2$ which equals one at zero and enforces these conditions whenever it equals one.
A linear or quadratic condition $f=0$ is imposed by a factor $1+f$.
For an ordinary block use $l-1$ linear equalities of bits.
For the cube in \eqref{eq:XYZ} use the eight equations \eqref{eq:cubebits}.
Indeed $Y_i=Z_i+c$ and $\sum_i Z_i=c$.
For an odd number of $X_i$ the choice takes one of $Z_i,Y_i$ at each index, with an odd number of $Y_i$.
For an even number $j$ it contains both at each chosen index, and their sum is $j(ng+c)=0$.
Thus both choices have sum zero.

For the two remaining types use the integer identity
\[
 x+y+z=\parity{x+y+z}+2\parity{xy+xz+yz}
\]
for bits $x,y,z$.
Iteratively replacing three bits by their parity reduces any odd list to one linear bit and any positive even list to two linear bits.
Each reduction records a quadratic bit, called a carry, whose integer contribution to the original count is two.
For type $\single{d}$ add the special bit to all bits in $\F$, which complements the choice if the special bit is one.
The full block has zero formal sum.
Require even counts in all $d$ positive classes and among the negative roots after this change.
The $d$ positive lists and the negative list have odd lengths, so each residual bit is zero.
Both sides have $(p-d)/2$ carries.
Equate them in pairs to ensure the same integer count on both sides.
The degree is at most $d+1+p-d=p+1$, as required.

For type $\doubletype$ let $z_1,z_2$ be the bits at $u,v$ in \eqref{eq:seven}.
Add $z_2$ to all bits, so that the special bits become $\rho=z_1+z_2$ and zero.
Complementing preserves sign balance and zero label sum since the full block has both properties.
Let $\eta=1$ for $r_0=0$ and $\eta=0$ for a leaf root.
When $\eta=1$ set aside one negative root bit $y_*$, and otherwise let $y_*=0$.
The other $p-2-\eta$ negative root bits form an odd list, which we reduce to one bit $L$.
For a leaf root set $x_{r_0}=L$, and for $r_0=0$ impose $L=0$.

Reduce each nonroot leaf list to one bit $x_h$.
The other nonempty positive lists, at labels among $0,e'=a+c,f'=a+d$, have even length.
Let $k$ be their number and reduce each to two bits $\xi_i,\xi_i'$ for $1\le i\le k$.
Let $s_0,s_{e'},s_{f'}$ be their parities at the indicated labels, with zero for an absent list, except that $s_0=y_*$ if $r_0=0$.
Impose the five linear equations
\[
 x_a=s_0,\quad x_b=\rho,\quad x_c=s_{e'},\quad x_d=s_{f'},\quad
 \rho=s_0+s_{e'}+s_{f'} .
\]
These equations ensure zero label sum in the formal four-dimensional space.
Indeed the negative roots for a leaf root are counted at that leaf by $L$, and the contributions at $a,b,c,d$ from the nonspecial positions are $\rho,\rho,0,0$.
The special label $u=a+b$ with bit $\rho$ cancels them.

There are $d_0=(p-3-\eta-2k)/2$ positive carries and $d_0+k$ negative carries.
Equate the positive carries to distinct negative carries and denote the other negative carries by $w_1,\ldots,w_k$.
Let $s_i'=\xi_i+\xi_i'$ and $A_i=\xi_i+\xi_i'+\xi_i\xi_i'$ in $\F$.
For a leaf root the five equations express $L$ as $\sum_i\delta_i s_i'$ for some $\delta_i\in\F$.
For $r_0=0$ the separate condition $L=0$ allows all $\delta_i=0$.
Each of the $d_0$ matched carries contributes the same even integer, either zero or two, to the positive and negative counts, and hence cancels in their difference.
In the following count all bits are regarded as integers in $\{0,1\}$, not as elements of $\F$.
The positive leaf count after removal of the matched carries is $\rho+\sum_i s_i'+y_*-L$.
Indeed the four leaf bits are $s_0,\rho,s_{e'},s_{f'}$, and a leaf root contributes $L$ to the negative count instead.
Since $\xi_i+\xi_i'+s_i'=2A_i$ over the integers, the total positive count minus $\rho$ is $2\sum_i A_i-L+y_*$.
The negative root count is $L+2\sum_i w_i+y_*$.
Thus sign balance is equivalent to the integer equality $\sum_i w_i+L=\sum_i A_i$.

We need conditions of total degree at most $2k$ implying this equality.
For $k=0$ it is automatic.
For $k=1,3$ use the elementary symmetric polynomial of degree $k$ in $w_1,\ldots,w_k,L,1+A_1,\ldots,1+A_k$.
The number of ones is $b=k+L+\sum_i w_i-\sum_i A_i\in[0,2k]$, since $L=1$ requires some $A_i=1$.
For $k=1,3$ and $0\le b\le2k$, $\binom bk$ is odd precisely for $b=k$.
Thus this factor equals one precisely for the required equality.
For $k=2$ impose $w_i=A_i+\delta_i s_i'L$ for $i=1,2$ over $\F$.
These conditions need only imply the integer equality $\sum_i w_i+L=\sum_i A_i$, not characterize every choice satisfying it.
If $L=1$, exactly one $\delta_i s_i'$ is one, and the corresponding $A_i$ is one, so the two equations lower the integer sum by one.
For $L=0$ the sums agree without a correction.
The total degree is at most $5+\eta+2d_0+2k=p+2$, and all the factors equal one at zero.
Complementing back if $z_2=1$ preserves both required equalities.

We now combine the conditions on all peripheral blocks.
There is one variable per actual pair, hence $(\ell+N)/2$ variables.
Multiply the block polynomials and impose $e-t$ linear conditions to make the actual sum of chosen peripheral positions zero modulo $H_1$.
Indeed, for each ordinary block its sum in $K$ is multiplied by the common choice bit.
For every other block each actual position differs from its formal lift by an element of $K$, and the chosen formal values sum to zero.
The errors modulo $H_1$ are therefore linear in the bits.
Finally require one specified central position to be missed.
The product equals one at zero and has degree at most
\[
  (\ell+B)/2+e-t+1\le(\ell+N)/2-1
\]
by \eqref{eq:budget}.
The sum of its values over all inputs vanishes over $\F$, since every monomial misses a variable.
Hence there is a nonzero input with value one.
The chosen central positions sum to zero modulo $H_1$ by the pairing and miss the specified position.
Minimality of $V$ modulo $H_1$ forces the central choice to be empty.
\end{proof}

\section{Two projections and the rank of the required differences}\label{sec:projections}

Call the positions in the nonempty union of pairs from Lemma~\ref{lem:pick} chosen and all others remaining.
For \eqref{eq:reduction} we need to partition the remaining peripheral positions into blocks.
The projections to $G/H$ and $G/G[4]$ bound the number of blocks that can require an enlargement of $K$.
Let $D_s$ be the sum of $d$ over blocks $\single{d}$ with chosen special position, and let $s_0$ count the other blocks $\single{d}$, including those missed entirely.
Let $b$ count all blocks $\doubletype$ and $W$ be the total cost of the chosen ordinary blocks.
For cubes let $f,p,u_0$ count those taken in full, in part, and missed, and let $J$ be the sum of the numbers $j$ of chosen $X_i$ over the partial cubes.
In particular $1\le j\le3$ in each partial cube.
Let $L_0=2e+D_s+2s_0+4b+W$.

\begin{lemma}\label{lem:loss}
We have
\begin{equation}\label{eq:loss}
 L_0+4f+J\le8,\qquad L_0+4(f+p+u_0)\le12.
\end{equation}
\end{lemma}
\begin{proof}
Remove the chosen pairs temporarily and partition the remaining peripheral positions into blocks of sum zero under $\pi$.
Keep the remaining ordinary blocks.
In $\single{d}$ the positive count minus the negative root count is $d-1$ if the special position remains, and zero otherwise, by the construction of Lemma~\ref{lem:pick}.
Use opposite projection pairs and, when needed, one block of length $d$ consisting of the special position and $d-1$ positive positions.
In $\doubletype$ use opposite projection pairs throughout.
In a missed cube use the four triples $X_iP_iY_i$.
A partial cube has $4-j$ remaining pairs $X_iP_i$ and $j$ remaining $Y_i$.
These four units all project to the element of order two, so pairing them yields two blocks of total cost $4-j$.
The total cost of the new blocks is $B-D_s-2s_0-4b-W-4f-J$.

Form a multigraph with a vertex for each projected block, a leaf for each central position and an edge for each remaining actual pair.
Loops count twice in the degree.
In a connected component with $a$ central leaves and cycle space of dimension $\beta$, the degree sum yields
\begin{equation}\label{eq:tree}
 a=2+\sum_{\text{blocks }S\text{ in the component}}(|S|-2)-2\beta .
\end{equation}
For each component meeting $V$, the sum of its central positions belongs to $H$.
Modulo $H_1$ these sums form a minimal zero-sum sequence, since a proper nonempty zero-sum subsequence would combine disjoint nonempty parts of $V$ into a proper zero-sum subsequence.
Since $H/H_1\cong C_2^{5-t}$, Lemma~\ref{lem:contraction} bounds the number of such components by $6-t$.
All blocks have length at least two, so components disjoint from $V$ have nonnegative cost.
Summing \eqref{eq:tree} and using \eqref{eq:budget} yields
\[
 N\le2(6-t)+B-D_s-2s_0-4b-W-4f-J
 \le N+8-L_0-4f-J .
\]

Next project to $G/G[4]\cong C_{n/2}$.
Keep the same blocks except that each remaining $X_iP_i$ and each remaining $Y_i$ now forms a block by itself.
Counting $|S|-2$ also for each singleton $S$, we obtain cost $-4$ for a missed cube and $-j$ for a partial cube.
Relative to the first projection, the cost decreases by eight for each missed cube and by four for each partial cube, so the total cost is
\[
 B-D_s-2s_0-4b-W-4f-8u_0-4p-J.
\]
The generators of $H_1$ are independent modulo the cyclic summand by Section~\ref{sec:blocks}.
Thus $G[4]/H_1\cong C_4\oplus C_2^{4-t}$, with Davenport constant $8-t$ by Lemma~\ref{lem:contraction}.
The sums of the central positions in components meeting $V$ form a minimal zero-sum sequence over $G[4]/H_1$ by the same argument as for $H/H_1$.
Thus at most $8-t$ components meet $V$.
A component disjoint from $V$ has cost $2\beta-2$ by \eqref{eq:tree}, negative only for a tree.
If there are $h$ such trees, they need at least $2h$ singleton leaves, so $2h\le4u_0+J$.
Each tree disjoint from $V$ has cost $-2$, while all other components disjoint from $V$ have nonnegative cost.
The cost of the components meeting $V$ is therefore bounded above by the total cost plus $2h$.
Summing \eqref{eq:tree} over these components and using \eqref{eq:budget}, we obtain
\[
 \begin{aligned}
 N&\le2(8-t)+B-D_s-2s_0-4b-W-4f-8u_0-4p-J+2h\\
  &\le N+12-L_0-4f-8u_0-4p-J+2h.
 \end{aligned}
\]
Since $2h\le4u_0+J$, this proves $L_0+4(f+p+u_0)\le12$.
\end{proof}

We next determine which differences suffice to partition the remaining positions into blocks.
Adjoining elements of $H/K$ to $K$ means passing to the inverse image in $H$ of their span.
By \eqref{eq:reduction}, each additional dimension requires a decrease of two in the total cost.
A chosen ordinary block releases its full cost.
For type $\single{d}$ with special position missed, the remaining block has the same type since the counts removed are even and the two signs balance.
When the special position is chosen, the remaining positions split into ordinary pairs after adjoining the span of $h_1,\ldots,h_d$ to $K$.
This releases cost $d$ for $d$ formal differences.

For type $\doubletype$ let $J_0\subseteq F$ be the set of labels of odd chosen multiplicity among the nonspecial positions, including negative roots.
Let $z_1,z_2$ be the two special bits, in the order $u,v$.
By Lemma~\ref{lem:pick}, the label sum vanishes in the formal four-dimensional space even when the map to $H/K$ has a nonzero kernel.
Since the numbers of chosen positive and negative positions are equal, we obtain
\[
 \sum_{h\in J_0}h=z_1u+z_2v,\qquad |J_0|\equiv z_1+z_2\pmod2.
\]
The even zero-sum subsets of $F$ are the empty set and
\begin{equation}\label{eq:planes}
 \{0,a,c,a+c\},\qquad \{0,a,d,a+d\},\qquad \{c,d,a+c,a+d\}.
\end{equation}
Indeed the columns $(1,h)$ have rank five, and the first two displayed sets are independent relations.
Taking symmetric differences with $\{0,a,b\}$, $\{0,c,d\}$ or $\{a,b,c,d\}$ yields the other three possibilities for the right hand sides.
Consequently $|J_0|$ is zero or four for $(0,0)$, three or seven for $(1,0)$, three for $(0,1)$ and four for $(1,1)$.

If both special positions remain, the remaining odd multiplicity set has sum $\tau$ and even size.
Lemma~\ref{lem:normalize} restores type $\doubletype$ at no extra cost.
If both are chosen, the four labels of $J_0$ together with $u,v$ span an affine space of dimension four by Lemma~\ref{lem:normalize}.
Indeed after translation the four leaves lie in the odd coordinate hyperplane and the special labels have even weight.
Adjoining their differences to $K$ makes the remaining positions ordinary opposite pairs and releases cost four.

Suppose just the special label $u'$ is chosen, the other being $v'$, and $|J_0|=3$.
The differences in $J_0$ span a plane $D_0$ and $u'+D_0=\{u'\}\cup J_0$.
The coset $v'+D_0$ misses $F$ since it is the translate of this last coset by $\tau$ and $F$ contains neither $v'$ nor two points of difference $\tau$.
In the quotient by $D_0$ the remaining nonspecial labels have odd total cardinality and sum $\bar v'$.
Their odd multiplicity set is therefore precisely the other three points of the four-point space.
Pair the positive positions in the root class with negative roots.
There are enough negative roots since the two other classes both have positive multiplicity and the excess of positive positions over negative roots is one.
The two nonroot classes have odd multiplicity, with independent differences from the root, and the remaining special label is the fourth point.
Thus after adjoining the image of $D_0$ to $K$ the residual block has type $\single{2}$ and the cost released is two.

Call a block $\single{d}$ \emph{active} if its special position is chosen.
A block $\doubletype$ is active if both special positions are chosen, or just one is chosen and $|J_0|=3$.
Its formal dimension for this reduction is four in the first case and two in the second.
Let $D_1$ be the sum of the formal dimensions of the active blocks, counting $\single{d}$ with dimension $d$ even if some differences already belong to $K$.
In each active block of formal dimension $d$ we distinguish $d+2$ chosen positions.
For $\single{d}$ retain one chosen representative of each positive label, one negative root and the special position.
For $\doubletype$ retain one representative of each label in $J_0$ and each chosen special position, thus four or six positions.
The required differences in $\single{d}$ are those between the $d$ positive labels and the root label.
In $\doubletype$ they are all differences between the distinguished labels, including the chosen special labels.
These differences span the indicated formal spaces.
Denote the dimension of the combined image modulo $K$ by $\kappa\le D_1$.
All other chosen positions in these blocks come in pairs of equal formal value.
The same holds for $\single{d}$ with special position missed and $\doubletype$ with $J_0=\varnothing$ and both special positions missed.

Two choices in $\doubletype$ require separate consideration.
We say that a block has \emph{four odd labels} if $z_1=z_2=0$ and $|J_0|=4$, and \emph{seven odd labels} if $|J_0|=7$.
For any $\doubletype$ we can adjoin the image of its whole formal space to $K$.
The remaining signs balance, so the positions then split into ordinary pairs and the cost decreases by four.

A full cube releases cost four.
In a partial cube the remaining positions have sum zero modulo $K$ since both the whole cube and the chosen positions have formal sum zero.
They form an ordinary block of length $8-j$ and cost $6-j$, releasing $j-2$.
Splitting this block into two ordinary blocks saves two more units.
For this purpose regard $X_iP_i$ as a single element of value $Z_i$.
The four chosen and four remaining elements have the same set of pair sums.
For $j=1,3$ the two lists differ by translation by $c$.
For $j=2$ they are $Z_i,Y_i,Z_l,Y_l$ and their counterparts at the complementary indices $r,s$.
The common pair sums are $ng+c,Z_i+Z_l,Z_i+Z_l+c$, since $2Z_i=ng$ and $Z_i+Z_l=Z_r+Z_s+c$.
Thus a pair sum in the enlarged subgroup on the chosen side suffices for the saving on the remaining side.

Suppose $f\ge1$.
Adjoin the required differences for each active $\single{d}$ and the image of the whole formal space for every $\doubletype$.
The dimension increases by at most $D'=D_s+4b$.
By \eqref{eq:loss}, $D'-(W+4f+J-2p)\le8-8f-2(W+J-p)\le0$, since $J\ge p$.
Thus the decrease in cost is $D'+W+4f+J-2p\ge2D'$ and \eqref{eq:reduction} holds.

Henceforth let $f=0$.
If there are no partial cubes or blocks with four or seven odd labels, adjoining the required differences costs $2\kappa$ and releases $D_1+W$.
The pairing imposes relations between differences from distinct blocks.

\begin{lemma}\label{lem:graph}
If there are no partial cubes and no blocks with four or seven odd labels, then $2\kappa\le D_1+W$.
\end{lemma}
\begin{proof}
For each active block retain its $d+2$ distinguished positions, where $d$ is its formal dimension.
Retain also the positions of all chosen ordinary blocks.
All other chosen positions come in pairs of equal formal value, so in $G/K$ every class $\{x,-x\}$ still has even multiplicity.
For this rank estimate alone, join the retained positions in pairs within each class.
The two ends of an edge thus have equal or opposite values in $G/K$, rather than necessarily opposite values.
This auxiliary pairing preserves only the even multiplicities of the classes $\{x,-x\}$ and does not change the actual pairing in $G$ or the union of actual pairs chosen in Lemma~\ref{lem:pick}.
The vertices are the active and ordinary blocks, and loops count twice in the degree.

It suffices to prove the bound in each connected component containing an active vertex.
Indeed, $D_1$ and $W$ are additive over the components, while the rank of their combined differences is at most the sum of the ranks.
In such a component let $D_1,W,\kappa$ denote the corresponding local quantities.
Suppose there are $a$ active vertices in $t_0$ different directions.
Split each active vertex into individual leaves, one for each distinguished position.
There are $l=D_1+2a$ leaves.
Each resulting component has at least one leaf.
By \eqref{eq:tree}, a tree with ordinary cost $W'$ has $2+W'$ leaves, and a component containing a cycle has at most $W'$.

Each tree imposes a signed sum relation on its leaves in $G/K$.
Indeed, the sum at every ordinary vertex is zero.
Starting from one such vertex, multiply the equations at successive vertices by signs so that the two values on each internal edge cancel.
The equality up to sign along the leaf edges then yields the relation, also valid for a single edge joining two leaves.

Index the directions of the active vertices by $j\in[1,t_0]$ and let $g_j\in G/K$ lift one of the two generators in direction $j$.
Each leaf retains the index of its vertex before splitting, including the special position of $\single{4}$ whose own projection lies in a different direction.
For a leaf $i$ of index $j$ the value in $G/K$ is $m_i g_j+h_i$ with $h_i\in H/K$ and $m_i=\pm1$, except that $|m_i|=d-1$ at the special position of $\single{d}$.
Under the induced projection $\pi:G/K\to C_n$ a tree relation has the form $\sum_j b_j\pi(g_j)=0$, where $b_j$ is the signed sum of the integers $m_i$ over the leaves of index $j$ in that tree.
Let $q_0$ count the trees with all $b_j=0$ as integers and let $q$ count the other trees.
Summing the leaf counts yields $l\le 2(q_0+q)+W$.

Let $e_1,\ldots,e_{t_0}$ be a basis of $C_2^{t_0}$ and assign to each leaf the vector
\[
 v_i=(h_i,\parity{m_i}e_j)\in (H/K)\oplus C_2^{t_0}.
\]
The vectors span a space of dimension at least $\kappa+t_0$.
Indeed, the differences between the vectors for the root and the $d$ positive labels in $\single{d}$, and all differences between distinguished vectors in $\doubletype$, have zero second component.
Their first components span the space of dimension $\kappa$ by the definition of the required differences.
The second components of all leaves span $C_2^{t_0}$.
At each active vertex the vectors sum to zero.
In $\single{d}$ the root, the $d$ positive labels and the special label have sum zero and the sum of the absolute multipliers is $2d$.
In $\doubletype$ the four or six distinguished labels sum to zero and all multipliers are odd.
Changing a lift adds $\parity{m_i}$ times the same binary element at the leaves of a vertex and so preserves these sums.
The vectors also sum to zero on each of the $q_0$ trees, since the cyclic parts cancel in the signed relation and signs on binary elements are immaterial.

The partitions of the leaves by active vertices and by components after splitting yield two families of incidence vectors.
Their only nonempty relation uses all the vectors in both families.
Indeed, in any relation between these incidence vectors the two sets containing each leaf must both participate or both be absent.
The original component was connected, so the same decision holds at every vertex and every component after splitting.
Consequently the $a+q_0$ relations just obtained are independent if $q>0$, and have at most one dependence otherwise.
Since $l=D_1+2a\le2(q_0+q)+W$, we obtain
\[
 \kappa+t_0\le l-a-q_0+\one_{\{q=0\}}
 \le (D_1+W)/2+\max\{1,q\}.
\]

Assume to the contrary that $2\kappa>D_1+W$.
The degree sum shows that $D_1+W$ is even, so $q\ge t_0+1$ and $D_1+W\le8$ since $\kappa\le5$.
On the $q$ trees the total of $\sum_j|b_j|$ is at most
\[
 2q+W+D_1-2a\le 2q+W+D_1-2t_0 ,
\]
since each active vertex of dimension $d$ contributes at most $d-2$ in excess of the number of its leaves.
For $t_0=1$ every nonzero relation has $|b_1|\ge n\ge8$, whence $D_1+W\ge6q+2\ge14$.
For $t_0\ge2$ every nonzero relation has even absolute sum since the generators are odd.
An absolute sum of two would identify two directions or annihilate a generator by doubling.
Thus $4q\le2q+W+D_1-2t_0$, so $D_1+W\ge4t_0+2\ge10$.
Both alternatives contradict $D_1+W\le8$.
\end{proof}

\section{Exceptional blocks and the proof of Theorem~\ref{thm:main}}\label{sec:exceptional}

Lemma~\ref{lem:graph} settles \eqref{eq:reduction} except when there are partial cubes or blocks with four or seven odd labels.
A block $\doubletype$ can contribute four or seven labels of odd multiplicity without contributing to $D_1$, and a partial cube with $j=1$ increases the cost by one before any further splitting.
We first treat seven odd labels, allowing partial cubes.
For four odd labels we distinguish whether a partial cube is present.

When testing necessary matching conditions modulo $K$, we may contract chosen ordinary blocks of length two.
The two partners of such a block are opposite modulo $K$, and a closed chain of ordinary pairs can be ignored.
We never infer a sign from cancellation of two equal positions.
For parity arguments only, use the unordered classes $[x]=\{x,-x\}$ in $G/K$.
In a direction with a common lift $g_0$, these classes at unit positions correspond bijectively to labels in $H/K$.
Each such class must have even total multiplicity among the chosen positions.
For sign arguments we count actual positions after contracting only ordinary inverse pairs.
A chosen ordinary block of length $l\ge3$ and cost $l-2$ supplies at most $2(l-2)$ odd positions, since a triple of sum zero has at most two.
A partial cube with $j$ chosen $X_i$ supplies at most $j$ odd positions in any one direction.
Indeed $\pi(X_i)$ and $\pi(P_i)$ are in different directions for $n\ge8$.

\begin{lemma}\label{lem:seven}
If a block has seven odd labels, the chosen pairs can be removed so that \eqref{eq:reduction} holds.
\end{lemma}
\begin{proof}
For this block $J_0=F$ and only the first special position is chosen.
The eight representatives have labels in $E=F\cup\{u\}=\{0,a\}+\{0,b,c,d\}$, one at each point.
The signs are negative at $r_0,u$ and positive at the other six points.
Let $A$ be the formal four-dimensional space and $K_0$ the kernel of its map to $H/K$.
By the definition of a configuration and \eqref{eq:loss}, $\dim K_0\le e\le2$.

If $K_0=0$, eight distinct classes must be supplied in this direction.
The remaining allowance in the first inequality of \eqref{eq:loss} is at most four.
A block $\single{d}$ contributes at most $d+2$ odd representatives if active and none otherwise.
A second $\doubletype$ contributes at most eight, with equality only for seven odd labels.
The capacity estimates for ordinary blocks and cubes thus force either a second block with seven odd labels, or equality throughout with only active $\single{2}$ blocks and ordinary triples or quadruples of positive cost.
In the former case the two sets of eight classes coincide, hence their affine difference spaces coincide.
Adjoining the common space to $K$ costs eight and makes the remaining positions of both blocks ordinary pairs by sign balance.

In the latter case $K=0$ and each of the eight classes has one representative from the other blocks.
Within a class, the positions of the first block have one sign and their partners have the opposite sign, since each side contributes only one label or one ordinary position.
Hence the eight representatives from the other blocks have projection sum $-4\pi(g)$.
But each $\single{2}$ contributes two representatives of each sign, and the even positions of the ordinary blocks cancel among themselves.
Thus $4\pi(g)=0$, contradicting $n\ge8$.

If $\dim K_0=2$, there is no further allowance.
After contraction of ordinary pairs, every positive position must match a negative position of this block.
The eight labels would then project to at most two points, whereas the image of $E$ has affine dimension two, a contradiction.
Suppose $\dim K_0=1$ and $a\notin K_0$.
Modulo $\langle a\rangle$ the four points $0,b,c,d$ have six distinct nonzero pair differences.
A translation by the nonzero element of $K_0$ therefore identifies either no pairs or two pairs in $E$, according as its image is absent from or present among these six differences.
Since $2e+4\ge6$, \eqref{eq:loss} excludes eight distinct classes.
In the other case the four singleton classes exhaust the capacity of either ordinary blocks of total cost two or one active $\single{2}$.
In the latter case all its differences belong to the image of $A$.
Adjoining the image of $A$ to $K$ increases the dimension by three and reduces the cost by $4+2=6$.

Finally let $K_0=\langle a\rangle$.
Modulo $\langle a\rangle$ the four classes are $0,b,c,d$ and each has even chosen multiplicity.
The remaining nonspecial odd labels are $0,c,d$, the images of $F\setminus\{a,b,c,d\}$, since all seven labels were chosen with odd multiplicity.
If the root class is $b$, adjoin the image of $b$ to $K$.
Otherwise adjoin the image of $b+r_0$ to identify $b$ with the root class.
In either case this costs one dimension, and $0,c,d$ still represent three distinct classes since $b,c,d$ were independent modulo $K$.
The root is now one of these classes and the other two have odd positive counts.
Since the positive count exceeds the negative root count by one, all positives in the root class can be paired with negative roots.
With the root as origin, the other two labels are independent and their sum is the new special label, since the four labels before translation are $0,c,d,c+d$.
This yields a block $\single{2}$, whose cost two and the new dimension are covered by the original cost four.

It remains to account for the other blocks when $K_0=\langle a\rangle$.
By \eqref{eq:loss}, $D_s+2s_0+W+J\le2$.
If there is an active $\single{2}$, then $W=J=0$.
Since every class from $E$ has even multiplicity, each class among the four representatives of $\single{2}$ also has even multiplicity.
They therefore represent at most two points, and the cost two covers the rank of at most one.
If a partial cube occurs, then $L_0\ge6$ forces $p=1$ by \eqref{eq:loss}.
Counting chosen positions shows that $j+W$ is even, so the decrease $j+W-2$ is nonnegative.
\end{proof}

\begin{lemma}\label{lem:four}
Suppose there is a block with four odd labels, no block with seven odd labels and no partial cube.
The chosen pairs can be removed so that \eqref{eq:reduction} holds.
Additional opposite pairs are needed only if $B'<B$.
\end{lemma}
\begin{proof}
Denote the block by $T$ and its four chosen odd labels by $R$, one of the planes in \eqref{eq:planes}.
We compare signs relative to the positive generator of $T$ and use its lift to identify the labels in this direction.
In particular no positive label of $T$ has the same formal label as its negative root, and $u,v$ are both absent from $F$.
We may restore $T$ by Lemma~\ref{lem:normalize}.
If $2\kappa\le D_1+W$ this suffices.
Otherwise $D_1\ge W+2$, since $D_1+W$ is even by counting chosen positions.
There are at most four units of allowance besides $T$ in \eqref{eq:loss}.

If a second $\doubletype$ occurs then $e=W=0$.
When both special positions of that block remain, both blocks can be restored.
Otherwise its four or six odd representatives are distinct since $K=0$.
Each class must occur an even number of times in the choice, so there are four representatives and their labels form the same plane $R$.
Consequently the second block has one chosen special position and three odd nonspecial labels.
If the positive projections agree, at most two negative labels in the second block are available for at least three distinct positive labels of $T$ in $R$, a contradiction.
If the positive projections are opposite, its chosen special position and any chosen negative root would both need to match the root of $T$.
Their labels are distinct, so no negative root can be chosen.
The integer sign balance would then permit only one positive position, contrary to three odd nonspecial labels.

When there is no second $\doubletype$, the two cost inequalities reduce to
\[
 W+2\le D_s,\qquad D_s+W+2e+2s_0\le4,\qquad D_s+W\equiv0\pmod2.
\]
Thus $(D_s,W)$ is one of $(2,0),(3,1),(4,0)$.
Suppose first that $s_0=0$.
A single $\single{4}$ cannot occur, since $K=0$ in this case and its five distinct principal unit classes need partners in the same direction, whereas $T$ supplies only four odd classes.
For a single $\single{2}$, failure of $2\kappa\le D_1+W$ requires rank two, so its four classes are distinct and parity forces the image of $R$ to consist of the same four classes.
In the other cases $K=0$.
For two blocks $\single{2}$ both must be in the direction of $T$, since a plane alone in a direction would have four unmatched classes.
For $\single{3}$ the special position must match the ordinary triple, being the only even position among the nonordinary blocks in the choice.
The principal direction is that of $T$, since the triple alone cannot match the four unit classes.
Relative to the generator of $\single{3}$ the two other positions of the triple project to $-1$ each, since their sum projects to $-2$.
Indeed each must match a unit position, as an internal opposite pair would force the third projection to be zero.
Their labels are distinct since their sum is the sum of the three independent labels of $\single{3}$.

In these cases count one representative of each unit label of odd chosen multiplicity in each block, including the two unit positions of the triple if present.
Each class contains at most three representatives, one from each contributing block, hence zero or two by parity.
Apart from $T$ the representatives have as many positive as negative signs, also for $\single{3}$ together with the triple.
The excess of positive representatives in $T$ is two for $r_0\in R$ and four otherwise, with membership tested in the formal label space.
A class with two positive representatives must contain a negative position whose label in its block has even chosen multiplicity.
The only such negative label is the root of $T$ when $r_0\notin R$.
Thus the excess is at most zero when $r_0\in R$ and at most two otherwise, a contradiction.

Suppose now that $s_0>0$.
Then $s_0=1$, $D_s=2$ and $W=e=0$.
There is an active block $P$ of type $\single{2}$ and one further block $T'$ of type $\single{d}$ with special position missed.
The chosen counts in $T'$ are even in each label, so the four labels of $P$ form the plane $R$.
Restore $T$ by Lemma~\ref{lem:normalize} and keep $T'$ with its remaining multiplicities.
We shall distribute the remaining positions of $P$ between ordinary pairs and these two blocks, enlarging $K$ by at most one dimension.

Use the lift $g$ of $T$ and denote the two positions $(-g+x)(g+y)$ by $x\to y$.
We may adjoin any even number of $r_0\to y$ to $T$ for $y\in F\setminus\{r_0\}$, since only the positive count at $y$ and the negative root count increase, by the same even number.
The change of basis in Lemma~\ref{lem:normalize} preserves this description in the original labels.
If $T'$ has the direction of $T$, the same operation is possible in $T'$ for any negative and positive labels of its nonspecial positions, since one is its root.
These operations also work modulo an enlarged $K$ by specifying the original formal labels for the added positions.
If $x=y$ modulo $K$, the two positions already form an ordinary block.
Adjoining the actual pair $(g+z)(-g+z)$ replaces $x\to y$ by $x\to z$ and $z\to y$.

If $P$ and $T$ have the same positive projection, identify their root labels by adjoining their difference to $K$.
The remaining positive labels of $P$ are in $R\subseteq F$ and their multiplicities are even.
Pair those equal to the root modulo $K$ with negative roots and adjoin all other positions in the indicated pairs to $T$.

Suppose the positive projections are opposite.
Denote the negative labels of $P$ relative to $T$ by $a_1,a_2$, its positive root by $b_1$ and its positive special label by $b_2$.
Thus $a_1+a_2=b_1+b_2$, and after the choice $P$ consists of even numbers of $a_1\to b_1$ and $a_2\to b_1$.
If $r_0\in\{a_1,a_2\}$, adjoin $a_1+a_2$ to $K$ and include all these pairs in $T$.

It remains to consider $r_0\notin\{a_1,a_2\}$.
Let $q=b_2$ if $b_2\ne r_0$, and $q=b_1$ otherwise, and denote the other $b_i$ by $r$.
The chosen positive position of $P$ at $q$ must match a negative position of $T'$ since neither $P$ nor $T$ has a chosen negative position at $q$.
In particular $T'$ has the direction of $T$, since the special position of $T'$ was missed.
By sign balance $T'$ also has a chosen positive position, with label $x$.
Since $K=0$ and its special position was missed, $T'$ has no internal opposite positions in the choice.
Thus $x\in\{r_0,a_1,a_2\}$, and after interchanging $a_1,a_2$ we have $x\in\{r_0,a_1\}$.
In particular $T'$ admits any even number of $q\to x$.

Adjoin $a_1+r$ to $K$, so $a_1=r$ and $a_2=q$ modulo $K$.
If $q=b_1$, then $r=b_2=r_0$, so $a_2\to b_1$ forms an ordinary pair and $a_1\to b_1$ can be included in $T$.
If $q=b_2$, then $a_1\to b_1$ forms an ordinary pair and $a_2\to b_1$ becomes $q\to r$.
For $x=r$ modulo $K$ include these pairs in $T'$.
Otherwise $x=r_0$ and for each $q\to r$ we adjoin the opposite pair $(g+r_0)(-g+r_0)$.
We can then include $q\to r_0$ in $T'$ and $r_0\to r$ in $T$.
Both multiplicities are even because the remaining count at $a_2$ is even.
In every case the cost decreases by two and the dimension increases by at most one.
All additional pairs have nonzero projection, as required.
\end{proof}

It remains to obtain \eqref{eq:reduction} when there is a partial cube and no block with seven odd labels.
Thus $p\ge1$, and we restore each block with four odd labels by Lemma~\ref{lem:normalize}.
Let $b_4$ count these blocks.
By Lemma~\ref{lem:loss},
\begin{equation}\label{eq:partial}
 D_1+W+J+4b_4\le8-2e,\qquad D_1+W+4p+4b_4\le12-2e .
\end{equation}
Adjoining the required differences increases the dimension by $\kappa$, while the decrease in cost before splitting any remaining part of a cube is $D_1+W+J-2p$.
Thus the change in the left side of \eqref{eq:budget} is
\begin{equation}\label{eq:delta}
 \Delta=2\kappa-D_1-W-J+2p.
\end{equation}
This integer is even.
Indeed a partial cube contributes $4+j$ chosen positions, an active block contributes its formal dimension modulo two, and an ordinary block contributes its cost modulo two.
All other contributions are even and the choice is a union of pairs.
Only $\Delta>0$ needs consideration.

An active $\single{d}$ whose differences have rank $d$ needs $d+1$ distinct unit classes in its principal direction, and four when $d=2$, since then its special position is also a unit.
For $d=4$ its special projection is in a different direction.
An active $\doubletype$ with six distinguished positions and rank four needs six distinct unit classes.
For two active blocks of dimension two and combined rank four, their two affine planes, if in the same direction, intersect in at most one point.
Thus they need at least six classes from other blocks in that direction, or four in each of two different directions.
For combined rank three with injective label spaces the intersection has size at most two and the number needed in a common direction is at least four.
These statements count odd multiplicities in the classes $[x]$.

Suppose two partial cubes have two cross pairs modulo $K$ between their chosen $Y$ positions, say $Y_i+Y'_{i'}\in K$ and $Y_l+Y'_{l'}\in K$.
Then $Y_i+Y_l\in H$ and $Y_i+Y_l\equiv Y'_{i'}+Y'_{l'}\pmod K$.
After adjoining $Y_i+Y_l$ to $K$, the remaining part of each cube splits into two ordinary blocks by the common pair sums in Section~\ref{sec:projections}.
The saving is four at an additional cost of at most two.
A pair of different chosen $Y$ positions in the same cube with sum in $K$ already saves two without enlarging $K$.
All tests for such pairs can be made modulo $K$.
Reassigning partners modulo $K$ among chosen positions for these tests does not change the actual pairs removed.

\begin{lemma}\label{lem:partial}
Suppose $p\ge1$ and no block has seven odd labels.
The chosen pairs can be removed so that \eqref{eq:reduction} holds.
\end{lemma}
\begin{proof}
For $\Delta\le0$ adjoining the required differences suffices, since no positions are added.
Suppose $\Delta>0$.
Since $\kappa\le D_1$, \eqref{eq:partial} and \eqref{eq:delta} yield
\begin{equation}\label{eq:capacity}
 W+J\le D_1+2p-2\le10-2p-W,\qquad D_1+W+J\le8-2e-4b_4.
\end{equation}
Thus $p\le3$, with $W\le2$ for $p=2$ and $W=0$ for $p=3$.

We first show that at most $W$ of the $4p-J$ chosen $Y$ positions need partners in ordinary blocks.
Pair as many of these positions with one another modulo $K$ as possible, pairing their former partners together whenever two positions are paired anew.
Denote by $u$ the number left without a $Y$ partner.
Since $\pi(Y_i)$ has order two and all other nonordinary positions project to elements of order $n$ or $n/2$, these $u$ positions must be joined to ordinary blocks.
Consider a connected component of the chosen ordinary blocks with $u'>0$ such ends and $r$ other ends.
By \eqref{eq:tree} its cost is $u'+r-2+2\beta$, and its attached positions have sum zero modulo $K$.
For $r=1$ the other projection would be zero or of order two, a contradiction.
For $r=0$ the number $u'$ is even and cannot be two by maximality of the pairing.
Hence $u'\ge4$ and the cost of the component is $u'-2+2\beta\ge2$.
This excludes $p=1$, since a partial cube has at most three chosen $Y$ positions, and $p=3$, since $W=0$ in that case.
For $p=2$ we have $J\ge2$, and \eqref{eq:capacity} implies
\[
 2\le W\le W+J-2\le D_1\le4-W\le2.
\]
Thus $W=J=D_1=2$ and $u'=4$.
Since $\Delta>0$ and $\kappa\le D_1=2$, \eqref{eq:delta} forces $\kappa=2$.
All ordinary cost is then used by a component with no odd ends.
The active plane needs four distinct classes in one direction, whereas the two cubes supply at most $J=2$ and \eqref{eq:partial} excludes any block with four odd labels.
Thus $r\ge2$ in every contributing component and $W\ge u$.

Suppose first that $\Delta=2$.
One pair of $Y$ positions within a cube or two such pairs across the same two cubes save the required two units by the common pair sums.
Otherwise at most $\binom p2$ pairs have two $Y$ positions, whence $W+J\ge u+J\ge4p-p(p-1)$.
For $p=2$ this requires $W+J\ge6$, whereas $W+J\le D_1+2$ and $D_1+W+J\le8$ imply $W+J\le5$.
For $p=3$ it requires $W+J\ge6$, contrary to $W+J\le4$.
For $p=1$ we obtain
\begin{equation}\label{eq:tight}
 W+J=D_1=\kappa=4,\qquad e=b_4=0,\qquad W=u=4-J .
\end{equation}

Next suppose $\Delta\ge4$, so $W+J\le D_1+2p-4$.
For $p=3$ we have $D_1=W=0$ and $J\ge3$, a contradiction.
For $p=1$ we have $2\le W+J\le3-e-2b_4$ by \eqref{eq:capacity} and the stronger inequality just obtained.
Indeed for $J=1$ at least one of three $Y$ positions needs an ordinary partner.
If $e=0$, two different $Y$ positions cannot be opposite since $Y_i+Y_l=ng+a_i+a_l\ne0$, by the condition on cube label spaces.
Then $W+J\ge4$.
Thus $e=1$, $W+J=2$ and $D_1=\kappa=4$.

For $p=2$ and $\Delta\ge4$, we have $2\le W+J\le D_1\le4-W-2e-4b_4$.
If $D_1=3$, the special position of $\single{3}$ must match an ordinary block since its projection has order $n/2$.
Hence $W=1$, $J=2$, $\kappa=3$ and the ordinary block of positive cost is a triple.
The four distinct principal classes of $\single{3}$ need both other ends of the triple since the cubes supply at most two in this direction.
Relative to the generator of $\single{3}$ these two ends both project to $-1$, since the third projects to $2$.
Their labels $x,y\in\{0,h_1,h_2,h_3\}$ would satisfy $x+y=h_1+h_2+h_3$ modulo $K$, contrary to rank three.
For $D_1=2$ or $4$ we have $W=0$ and $2\kappa\ge D_1+J$.
For $D_1=2$ this requires a plane of rank two.
For $D_1=4$ it requires rank at least three and $K=0$.
In either case at least one direction needs four distinct classes from the cubes by the class counts above.
Thus $J\ge4$, forcing $J=D_1=\kappa=4$.

All remaining cases have $D_1=\kappa=4$, $b_4=0$ and $W+J\le4$.
In each direction at most four odd ends can be supplied by ordinary blocks and cubes.
For $W+J=2$ this follows from the total bound $2(W+J)$, and for $p=2$ from $W=0$ and $J=4$.
In \eqref{eq:tight} equality $W=u$ forces each contributing ordinary component to be a tree with exactly two other ends, and every other ordinary block has cost zero.
For $u'=1$ the other ends cannot both lie in one odd direction, since their projections would sum to $0$ or $\pm2a$ for an odd $a$, never $n/2$.
For $u'\ge2$ their number is at most $u'$.
Thus in this case as well the bound in one direction is $W+J=4$.

Since $D_1=\kappa=4$, a single $\single{4}$ requires five distinct unit classes in one direction, and a single $\doubletype$ with six distinguished positions requires six.
Two planes in one direction intersect in at most one class and thus require at least six classes in that direction.
The bound of four in each direction leaves only two planes in different directions, with four distinct classes in each.
All $2(W+J)$ available odd ends are needed and must account for these eight distinct classes, so $W+J=4$.
Since the values of the $P_i$ of one cube coincide modulo $K$, two chosen $P_i$ in that cube would supply only one class.
Hence each partial cube must have $j=1$, excluding $p=2$ since in that case $J=4$.
We are in \eqref{eq:tight} with one cube, $J=1$ and $W=3$.
Both planes come from $\single{2}$, since an active $\doubletype$ with four distinguished positions would contribute four to $L_0$ instead of two in $D_1$, contrary to \eqref{eq:loss}.
There is no further nonordinary block with a nonempty choice by the same inequality.
Each of the four classes in either plane has exactly one partner supplied by a cube or an ordinary block.
All positions of the plane in that class have the same sign, so precisely one of them is chosen.
The six odd ends supplied by ordinary blocks require three trees with one $Y$ end each.
After contracting ordinary inverse pairs these are three triples.

Let $X_i,P_i$ be the chosen positions of these types in the cube.
Their directions are the two plane directions, so each triple has one end in each direction besides the partner of a $Y_l$ with $l\ne i$.
Adjoin the two plane difference spaces to $K$ to obtain $K'$.
All unit values in each plane now agree up to sign modulo $K'$, so the three triples satisfy
\[
 -Y_l+\varepsilon_l X_i+\eta_l P_i=0\pmod{K'},
 \qquad \varepsilon_l,\eta_l\in\{1,-1\},\quad l\ne i .
\]
Projection to $C_n$ forces $\varepsilon_l=\eta_l$, since $\pi(X_i+P_i)=n/2$ and changing just one sign changes the sum by twice a generator.
The partners of the four chosen positions of the plane in the direction of $X_i$ are $X_i$ and the three ends of the triples in this direction.
Their projections sum to zero by Lemma~\ref{lem:pick}.
Thus
\[
 \left(1+\sum_{l\ne i}\varepsilon_l\right)\pi(X_i)=0.
\]
Since $1+\sum_{l\ne i}\varepsilon_l\in\{-2,0,2,4\}$ and $\ord(\pi(X_i))=n\ge8$, we have $\sum_{l\ne i}\varepsilon_l=-1$.
Exactly two signs $\varepsilon_l$ are negative, and for either such $l$ we have $\eta_l=\varepsilon_l=-1$, whence $Y_l+Z_i\in K'$.
By the common pair sums in Section~\ref{sec:projections} the remaining cube splits into two ordinary blocks modulo $K'$, saving the required two units.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If \eqref{eq:exclusion} fails for $n\ge8$, Proposition~\ref{prop:initial} yields a configuration.
For the same $V,H_1$ minimize $B$ and then $\ell$ as in Section~\ref{sec:choice}.
Lemma~\ref{lem:pick} yields a nonempty union of pairs disjoint from $V$.

We verify \eqref{eq:reduction} for this choice.
If a cube is taken in full, the estimate for $f\ge1$ in Section~\ref{sec:projections} covers all the required differences.
For $f=0$ a block with seven odd labels is covered by Lemma~\ref{lem:seven}, even in the presence of partial cubes.
In the absence of such a block, Lemma~\ref{lem:partial} treats $p\ge1$ and Lemma~\ref{lem:four} treats four odd labels when $p=0$.
Otherwise Lemma~\ref{lem:graph} yields $2\kappa\le D_1+W$, where $\kappa$ is the increase in dimension and $D_1+W$ is the decrease in cost.

In each reduction the chosen positions form entire actual pairs.
Only Lemma~\ref{lem:four} can introduce additional pairs, and then the total cost decreases strictly.
Thus \eqref{eq:reduction} holds and implies \eqref{eq:budget} for the new blocks modulo $K'$.
An ordinary block needs only sum zero modulo $K'$.
For the other blocks we compose the formal label maps with the quotient map or use the labels constructed in Section~\ref{sec:projections} and in this section.
A surviving $\doubletype$ undergoes only an affine change of basis, changes of multiplicities and passage to a further quotient.
Thus the kernel dimension increases by at most $\dim K'-e$, as required.
If $K'=0$, then $K=0$ and all original label maps were injective.
A reduction from $\doubletype$ to $\single{2}$ requires either a plane in the kernel of the induced map from the four-dimensional label space to $H/K'$ or a nonzero original kernel.
Neither is possible when $K'=0$.
Changing multiplicities by even numbers and the change of basis in Lemma~\ref{lem:normalize} preserve injectivity.
A surviving cube is unchanged, and all projections are still nonzero.
Thus we have a configuration for the same $V,H_1$ with smaller cost or, at equal cost, fewer peripheral positions, a contradiction.

This proves \eqref{eq:exclusion}.
Since equality in \eqref{eq:bounds} persists as $k$ increases, we have $\ks(G)>n/4$.
Together with Proposition~\ref{prop:upper} this yields $\ks(G)=n/4+1=\lceil(n+1)/4\rceil$ for $n\ge8$.
Proposition~\ref{prop:small} settles $n=2$ and $n=4$.
\end{proof}

\section*{Acknowledgements}
This work was supported by the National Natural Science Foundation of China (Grant No. 12671389).

\section*{Declaration of generative AI and AI-assisted technologies}
The authors used a large language model during the preparation of this manuscript for assistance with mathematical exploration, checking arguments, organization and language editing.
The authors are responsible for the mathematical statements, proofs, references and final text.

\end{document}